\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{193759}
\definecolor{teal}{HTML}{006863}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Gaussian Two-Means with Separate and Pooled Data},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\roundhead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\roundhead{Gaussian Two-Means with Separate and Pooled Data\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\roundhead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}
\newcommand{\eps}{\varepsilon}

\newcommand{\cV}{\mathcal V}

\newcommand{\sign}{\operatorname{sign}}
\newcommand{\diag}{\operatorname{diag}}

\allowdisplaybreaks[2]
\newcommand{\loss}{\mathcal L}

\begin{document}
\thispagestyle{empty}
\noindent{\color{teal}\rule{.13\linewidth}{2.5pt}}\par
\vspace{9pt}
\noindent{\fontsize{23}{27}\selectfont\bfseries\color{ink} Gaussian Two-Means with\\[3pt]Separate and Pooled Data\par}
\vspace{10pt}
\noindent{\large Joshua Nunley}\par
\vspace{14pt}
\noindent\textbf{Abstract.}
How much training improvement must two clusterings give up to agree
on future observations? For Gaussian two-means we solve this problem
with joint access to both samples and when each fit sees only its own
sample. We compare replacing a fraction of the rows with perturbing
every entry. At any fixed intermediate agreement, replacing a small
fraction of rows costs twice as much to first order under separate
access. With entry noise the pooled loss is linear and the separate loss
decays only as the inverse square of a logarithm. We give exact tradeoffs
at all noise levels, allowing different measurable rules with a common
random seed under separate access. For entry noise the same polynomial
orders describe attainable gain and agreement and the predictability
of a single fit.
We give product algorithms for pooled access and for separate access
with shared rows. Dimension and observations per dimension diverge
before the perturbation shrinks.

\section{The value of seeing both samples}\label{sec:question}

Two analysts want to fit slightly different versions of the same data
set. They can share their data, or they can agree on a plan before
either sees any observations. Does this distinction matter if only a
small part of the data will change? Even for Gaussian noise, the answer
depends sharply on how the data change.

Let \(X_1,X_2\) each have \(n\) independent standard Gaussian rows in
\(\R^d\). Fix \(0\le\rho\le1\) and write \(\delta=1-\rho\).
In the \emph{shared-row} experiment the same \(\lfloor\rho n\rfloor\)
rows occur in both samples at known fixed positions. All remaining
rows are independent of one another and of these common rows.
In the \emph{entry-noise} experiment corresponding entries are jointly
normal of correlation \(\rho\), independently across positions.
We take the joint limit \(d\to\infty\), \(\eta=\sqrt{d/n}\to0\)
with no further rate condition.

For one sample \(X\) with rows \(X_i\) and two sites \(A=(a_1,a_2)\)
write \(\mu=\sqrt{2/\pi}\) and define training gain by
\begin{equation}\label{eq:score}
 S_X(A)=\frac{n^{-1}\sum_i(\|X_i\|^2-\min_j\|X_i-a_j\|^2)-\mu^2}
                   {2\mu\eta}.
\end{equation}
For opposite sites \(\pm\mu v\), \(\|v\|=1\), this becomes
\[
       H_X(v)=\frac{n^{-1}\sum_i|X_i^\top v|-\mu}{\eta}.
\]
Each fixed such pair is population optimal and has gain tending to
zero. Choosing the direction from the sample can give a positive
limiting gain. We ask how large the \emph{smaller} of the two gains
can be when the resulting classifiers must agree.

Classify the same fresh standard Gaussian point by the nearer site of
each fit, breaking ties by the first index. Agreement is the probability
of the same label after the better labeling. For opposite sites the
angle formula gives
\[
             A(r)=1-\arccos(r)/\pi,\qquad r=|v_1^\top v_2|.
\]
Thus \(r=0\) means chance agreement and \(r=1\) identical predictions.

With \emph{pooled access} a single procedure sees both matrices to choose
both fits. With \emph{separate access} each fit is measurable in its own
matrix and a common random seed independent of the data. The seed may
include private coins. The procedures may differ. All computation is
allowed. A product budget, when stated, counts a multiplication by
one matrix or its transpose against a single vector as one request.
The cap is on both samples together. It may grow arbitrarily slowly,
including sublinearly in \(d\).

\subsection{Four costs on the same scale}

The single-sample optimum tends in probability to \(V\), where
\[
 K(x)=\frac2\pi\arcsin x,\quad L(x)=K'(x),\quad
 D(x)=\sqrt{L(x)},\quad
 I(r)=\int_0^r D(x)\dd x,\quad V=I(1).
\]
In each experiment call the largest limiting gain attainable on both
samples with agreement at least \(A(r)\) the \emph{value}. We allow
vanishing errors in all three lower targets. A value \(g\) means
simultaneous attainment up to such errors in probability, and
probability tending to zero of exceeding \(g\) by any fixed amount on
both samples with the required agreement, even with vanishing slack.
The \emph{loss} is \(V-g\). Theorems below give upper bounds for all
measurable procedures.

\begin{theorem}[Four small-noise laws]\label{th:four}
Fix \(0<r<1\). Let \(\delta\downarrow0\) after the dimension limit.
The following equivalents hold for the losses at agreement \(A(r)\).
\[
\begin{array}{lcc}
 &\text{Pooled access}&\text{Separate access}\\[2pt]\hline
 \text{Shared rows}&\delta C_s(r)&2\delta C_s(r)\\[2pt]
 \text{Entry noise}&\delta C_e(r)&c(r)^2/\log^2(1/\delta)
\end{array}
\]
Here
\begin{align}
    4C_s(r)&=I(r)-K(r)/D(r),&
    4C_e(r)&=rD(r)-K(r)/D(r),\label{eq:constant}\\
    c(r)&=\frac{\pi}{\sqrt{12}}
       \left(\int_0^r \left(\frac{D'(x)^2}{D(x)}\right)^{1/3}\dd x\right)^{3/2}.
       \label{eq:fourconstant}
\end{align}
At \(r=1\) the shared-row equivalents extend by continuity. For entry
noise the pooled cost is of order \(\delta^{3/4}\), whereas separate
access costs exactly \(V\) at every \(\delta>0\).
\end{theorem}

At independence both perturbations give the same experiment. To obtain
identical predictions, the best pooled value is \(V/\sqrt2\) and the
separate value is zero. On one unchanged sample the value is \(V\).
The contrast persists at intermediate agreement even for small
perturbations. We next state the exact laws behind this table.
\subsection{Shared rows under separate access}

\begin{theorem}[The common part of a sample]\label{th:shared}
With known shared rows and separate access the value at \(0<r<1\),
\(0\le\rho<1\) is
\begin{equation}\label{eq:common}
 G_\rho(r)=\sqrt\rho\, I(r)+(s-r)D(s)+V-I(s),
 \qquad K(s)-\rho K(r)=(s-r)L(s),\qquad r<s<1 .
\end{equation}
The scalar root is unique. At zero the value is \(V\) and at one
it is \(\sqrt\rho\,V\). For every overlap, both gains and the prescribed
absolute overlap are attainable in probability using identical
procedures under any diverging product cap.
\end{theorem}

The first part of each direction uses the common rows alone. After
the analysts separate, a constant price \(D(s)\) for the next part
makes the delayed information from the private rows usable.
The scalar equation says exactly when this price can return to the
single-sample schedule. For \(\rho=1\) both analysts can emulate a
pooled procedure and attain \(V\) at any overlap.

\subsection{Pooled access in both experiments}

Use one cross function for each experiment,
\begin{equation}\label{eq:models}
 K_\rho(y)=
 \begin{cases}\rho K(y)&\text{shared rows},\\
               \rho K(\rho y)&\text{correlated entries},\end{cases}
                     \qquad M(y)=K_\rho'(y).
\end{equation}
Define the cost by a one-dimensional path problem,
\begin{align}
 \ell(u,c)&=1-\tfrac12\sum_{\pm}
                 \sqrt{(1\pm u)(1\pm(1-c)u)},\nonumber\\
 f(x,y,u)&=D(x)\ell(u,1-M(y)/L(x)),\nonumber\\
 \loss_\rho(r)&=\min_y\int_0^1 f(x,y(x),y'(x))\dd x .\label{eq:cost}
\end{align}
Minimize over nondecreasing \(1\)-Lipschitz curves from \(y(0)=0\) to
\(y(1)=r\). Values of the integrand at \(x=1\) are immaterial.
Here \(0\le y\le x\), so \(0\le M(y)/L(x)\le1\).
Cauchy--Schwarz gives \(0\le\ell\le1\).

\begin{theorem}[Joint training]\label{th:joint}
Fix \(0\le r,\rho\le1\). Under pooled access, among pairs of two-site fits with agreement
at least \(A(r)\), the supremum of the smaller gain converges in
probability to \(V-\loss_\rho(r)\). The supremum of the average gain
has the same limit. One can attain this limit in both samples at once
with opposite sites and inner product exactly \(r\).

This attainment holds under any deterministic diverging cap on the
total number of products by \(X_1,X_2\) and their transposes. Each
product with a single vector counts once. The procedure may use
independent randomness and arbitrary computation between requests.
\end{theorem}

The unrestricted optima allow all pairs, even when both sites on each
sample can move freely. The product assertion includes every diverging
sublinear cap. It concerns how much data access suffices. We make
no assertion about the terminal score of Lloyd iteration.

At \(r=0\) the constant curve costs zero, so the best one-sample gain
also tends to \(V\). At \(\rho=1\) the curve \(\min(x,r)\) costs zero
for every \(r\). For \(\rho<1\) and \(r>0\) a minimizing curve must move
on a set of positive measure, where Cauchy--Schwarz is strict. Thus
even the best agreement of two fits with gains tending to \(V\) tends
to chance at every fixed positive perturbation. At \(r=1\) only \(y=x\)
is possible. In particular, independent samples give limiting common
gain \(V/\sqrt2\).
\begin{theorem}[One initial value]\label{th:shot}
For \(\rho<1\) and \(0<r<1\) the minimizer is unique. Start at \(y=0\)
with price \(j_0>0\) and solve
\begin{equation}\label{eq:shot}
     f_u(x,y,u)=j,\qquad y'=u,\qquad j'=f_y(x,y,u).
\end{equation}
The endpoint \(y(1)\) varies continuously and strictly increasingly
from zero to one as \(j_0\) goes from zero to infinity. Choose the
initial value giving \(y(1)=r\). The slope lies in \((0,1)\) for
\(x<1\) and tends to zero at one.
\end{theorem}
For example, replacing one row in ten costs about \(0.48\%\) of the
optimal gain to retain almost \(80\%\) agreement. Identical predictions
cost over five times as much. Table~\ref{tab:cost} reports the loss
in units of~\eqref{eq:score}. The two experiments perturb the data
in different ways at the same limiting mean entry correlation after alignment.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lrrrr@{}}
\hline
Overlap \(r\) & 0.50 & 0.80 & 0.95 & 1.00 \\
Agreement & 66.67\% & 79.52\% & 89.89\% & 100.00\% \\
\hline
Shared rows, $0.90$ & 0.001103 & 0.004614 & 0.010671 & 0.024206 \\
Shared rows, $0.99$ & 0.000064 & 0.000328 & 0.000842 & 0.002393 \\
Correlated entries, $0.90$ & 0.002772 & 0.011873 & 0.030224 & 0.074079 \\
Correlated entries, $0.99$ & 0.000150 & 0.000808 & 0.002490 & 0.013467 \\
\hline
\end{tabular}
\caption{Estimated losses \(\loss_\rho(r)\) for the indicated \(\rho\).
Subtract the entry from \(V\simeq0.955978\) for the simultaneous gain.
These numerical illustrations are independent of the proofs.}\label{tab:cost}
\end{table}

\subsection{Small changes in the sample}

Write \(\delta=1-\rho\). The next result concerns the limiting cost
function, with the dimension limit already taken.

\begin{theorem}[Small perturbations]\label{th:price}
For each fixed \(0<r<1\), as \(\delta\downarrow0\),
\(\loss_{1-\delta}(r)\sim\delta C(r)\), where
\(C=C_s\) for shared rows and \(C=C_e\) for correlated entries as in~\eqref{eq:constant}.
Both coefficients increase strictly from zero. At perfect agreement
the shared-row loss is \(V(1-\sqrt{1-\delta/2})\sim\delta V/4\).
For correlated entries the coefficient in~\eqref{eq:constant} diverges
as \(r\uparrow1\), and at \(r=1\) the loss is asymptotic to
\begin{equation}\label{eq:perfect}
 \delta^{3/4}\frac{\mu}{2^{1/4}}
 \int_0^\infty s^{-1/4}
        \left(1-\sqrt{(1+\sqrt{s/(s+1)})/2}\right)\dd s .
\end{equation}
Uniformly for \(0<\delta<1\), \(0<r\le1\), up to absolute constant factors,
\begin{equation}\label{eq:uniform}
 \loss_{1-\delta}(r)\asymp\delta r^2(r+\sqrt\delta)
 \begin{cases}
 1&\text{shared rows},\\
 (1-r+\delta)^{-1/4}&\text{correlated entries}.
 \end{cases}
\end{equation}
\end{theorem}

Thus near chance agreement the behavior changes at \(r\) of order
\(\sqrt\delta\). Near perfect agreement there is a second change for
entry noise when the angle between the directions is of order
\(\sqrt\delta\). No uniform convergence rate in dimension is asserted.

\subsection{Separate access with entry noise}

Here the exact region needs a sequence of coefficients. We state
it for unit directions and gains \(H_X\), writing \(X,X'\) for the two
matrices, \(h=D\) for the curvature root, and using \(m_0\) as a degree
index only in the polynomial assertions. The loss for arbitrary sites
is the same by Section~\ref{sec:sites}.
A profile \(p=(p_m)_{m\ge1}\) is a sequence of nonnegative numbers of
sum \(a\le1\). Write
\begin{align}
 S(z)&=\sum_{m\ge1}p_m z^{m-1},&
 P(z)&=zS(z),&
 \sum_{m\ge1} q_m z^m&=z^2K(P(z)),\label{eq:series}\\
 \cV(p)&=\sum_{m\ge1}\sqrt{p_m q_m}+\int_a^1 h(x)\dd x .
 \label{eq:value}
\end{align}
We use \(0^0=1\). The \(q_m\) are nonnegative and sum to \(K(a)\le1\).
A mass \(p_m\) describes squared length carried by polynomial order
\(m-1\) of the input. It contributes \(p_m\rho^{m-1}\) to overlap.
The missing mass \(1-a\) can still improve the fit. It contributes
nothing to overlap at fixed \(\rho<1\).

For a statistic \(T(p)\), let
\[
 \mathcal R(T)=\overline{\bigcup_p
   \{(s,r)\in\R\times[0,1]: s\le\cV(p),\ r\le T(p)\}} .
\]

\begin{theorem}[Separate samples with entry noise]\label{th:pair}
The unrestricted maximum of \(H_X\) converges in probability to \(V\).
For each fixed \(0\le\rho<1\) and every pair of procedures, the distance
of the smaller gain and absolute overlap to \(\mathcal R(S(\rho))\)
tends to zero in probability. For each profile, identical procedures
can attain both gains \(\cV(p)\) and absolute overlap \(S(\rho)\) in
probability.
\end{theorem}

Here \(\mathcal R(S(\rho))\) uses the map \(p\mapsto S(\rho)\).
Lower targets throughout the closed region follow by diagonal choice.
For instance \(p=0\) gives the full gain twice at zero overlap. With
\(p_1=1\) the two analysts agree perfectly and get zero gain.
Intermediate points are already possible with \(p_1=p_3=1/2\).
Then \(q_3=1/\pi\), the gain is \(1/\sqrt{2\pi}\), and absolute overlap is
\((1+\rho^2)/2\).

\begin{theorem}[Predicting a single fit]\label{th:predict}
Let \(m_0\ge0\) be a fixed integer and \(T_{m_0}(p)=\sum_{m\le m_0+1}p_m\).
Given one sample, let \(W\) be the span of any fixed number of vector
polynomials of degree at most \(m_0\) in its entries. Their coefficients
may depend on the independent seed. For every procedure the distance of
\((H_X(v),\|\operatorname{proj}_W v\|^2)\) to \(\mathcal R(T_{m_0})\)
tends to zero in probability. For each profile there exist a fit and
a single polynomial vector attaining both upper endpoints in probability.
\end{theorem}

In the upper bound an analyst can use the entire sample to choose the
best vector in the span. Its generators may be arbitrarily ill-conditioned.
For attainment one chooses the generator as well. A prescribed deterministic
line could not give the preceding positive gain at \(T_2=1\).

\subsection{The scale of perturbations}

Put
\begin{equation}\label{eq:scale}
 b(x)=\left(\frac{h'(x)^2}{h(x)}\right)^{1/3},\qquad
 B(r)=\int_0^r b(x)\dd x,\qquad c(r)=\frac{\pi}{\sqrt{12}}B(r)^{3/2}.
\end{equation}
Thus \(b(x)=\mu^{1/3}2^{-2/3}x^{2/3}(1-x^2)^{-3/4}\), so
\(c(1)\) is finite. Let \(r(c)\) be the inverse on \([0,c(1)]\)
and set \(r(c)=1\) above that interval.

\begin{theorem}[Sharp transition]\label{th:sharp}
Fix \(c>0\) and set
\[
 L=c/\sqrt{\eps},\qquad \rho_\eps=\exp(-e^{-L}),\qquad
                            m_\eps=\lfloor e^L\rfloor .
\]
Require both gains in Theorem~\ref{th:pair}, or the one gain in
Theorem~\ref{th:predict}, to be at least \(V-\eps\). The best absolute
overlap at \(\rho_\eps\) and the best squared projection at \(m_\eps\)
both tend to \(r(c)\) as \(\eps\downarrow0\).

Precisely, for every \(\gamma>0\) and all sufficiently small fixed
\(\eps>0\), the probability of meeting the gain requirements and
exceeding \(r(c)+\gamma\) tends to zero for any procedures. There are
procedures meeting the gain requirements and reaching at least
\(r(c)-\gamma\) with probability tending to one.
\end{theorem}

Dimension comes first. We make no assertion for an arbitrary sequence
of tolerances shrinking with dimension. The parameter in the theorem
satisfies \(1-\rho_\eps\sim e^{-L}\). The standard deviation of the added
noise is \(\sqrt{1-\rho_\eps^2}\sim\sqrt2\,e^{-L/2}\).

At any fixed correlation below one, gains converging to \(V\) force
absolute overlap tending to zero in probability. Indeed the profiles'
\(S(\rho)\) are nondecreasing, so the upper bound at \(\rho_\eps\)
also bounds the fixed-correlation region. Now let \(c\downarrow0\).
The same argument applies to every fixed polynomial degree.
At perfect agreement with entry noise the distinction is particularly simple.
Since \(S(\rho)\le p_1+\rho(1-p_1)\), overlap tending to one at fixed
\(\rho<1\) forces \(p_1\to1\) for any approximating profiles.
Then \(q_1=0\) and Cauchy--Schwarz bound the sum in~\eqref{eq:value}
by \(\sqrt{1-p_1}\). The integral tends to zero too. The best limiting
smaller gain at that agreement is therefore zero.
\subsection{Context and proof strategy}

Clustering stability is often assessed by comparing solutions obtained
on resampled data \citep{shamir,luxburg}. Here we optimize the procedures
themselves, including how they coordinate. The information constraint
under separate access is familiar from noninteractive correlation
distillation and simulation \citep{nicd,sim}. Shared randomness makes
agreement alone free. Each fit must also earn a gain on its own input.

The one-sample optimum and geometry of several fits on one Gaussian
matrix are studied in \citet[Theorems 10--11]{rigidity}. Prescribing
the overlap of two fits on one matrix leaves open how to coordinate fits on
two different inputs. Our proofs do not require those results.
\citet{hss} study projection pursuit at fixed positive aspect ratio
under regularity constraints. \citet{zhangsun} connect noise sensitivity
and query complexity for the binary perceptron. Our separate-access
converses permit unrestricted sensitivity. We use the idea of many
correlated inputs from work on stable and low-degree optimization
\citep{gjw,hs,sellke,hsstable}. See also \citet{assaad,jones} on Gaussian
polynomial decompositions.

Our Gaussian comparison is related to constrained spherical spin systems
\citep{pantala,ko,kocs,chen}. For shared rows the cross covariance
after replacement is a constant multiple of the one-sample covariance.
In this case the coupled bound of \citet{chhs}, in the form used by
\citet{chensen}, already gives a route to the pooled lower bound on
loss with first-order coefficient \(C_s(r)\). We give the adaptation
in Section~\ref{sec:precursor}. Attainment requires a construction on
the samples. For a related algorithmic setting see \citet{hsalgorithm}.

Even separately, for fixed \(\rho>0\) the analysts can use the same
near-optimal direction fitted on the common rows to get
\(\sqrt\rho\,V\) on each sample at perfect agreement. Indeed the
private rows are independent of this direction and their centered
contribution vanishes in probability. Thus the linear order of the
shared-row loss alone would miss the distinction. Theorem~\ref{th:shared}
gives its sharp dependence on agreement, including the factor of two
in Theorem~\ref{th:four}. For entry noise the covariance multiplier
varies with polynomial degree. Moreover, maximizing over a pair of
directions does not enforce that each is chosen from its own input.
Theorem~\ref{th:pair} imposes that constraint on the two gains and the
overlap simultaneously, with no regularity restriction on the rules.

Section~\ref{sec:upper} gives one comparison for all the upper bounds.
Sections~\ref{sec:shoot} and~\ref{sec:rate} show how a single curve
solves the pooled problem. Its two eigenvalue equations supply one
monotone interpolation rate. The product construction in
Section~\ref{sec:algorithm} also provides the tools for the separate
shared-row law in Section~\ref{sec:shared}. There a conditional second
moment identifies what can survive private resampling. For separate
entry noise we instead extract polynomial orders in
Section~\ref{sec:visible}, price them on a cube and realize them by
Hermite polynomials. The final sections compare the sharp costs.
\section{One Gaussian comparison for the four costs}\label{sec:upper}

Take \(k\) fixed input matrices with standard Gaussian entries.
At each row the inputs have correlation matrix \(C\) independently
across coordinates, with independent groups of rows. We allow a fixed
finite list of row types, each with its own \(C\) and deterministic
frequency converging with \(O(1/n)\) error. Write \(\E_C\) for the
average with the limiting frequencies. Write \(T\) for a list of
\(k\) unit directions as columns, with prescribed Gram \(P\), and
\(g(T)\) for the sum of their \(H\) scores on the respective inputs.
For a standard normal pair of correlation \(t\) set
\begin{equation}\label{eq:cov}
 \chi(t)=\cov(|G|,|G'|),\qquad
 \Xi(R)=\sum_{i,j=1}^k\E_C\chi(C_{ij}R_{ij}).
\end{equation}
Differentiating the density in \(t\) and integrating by parts once in
each variable gives \(\chi'=K\) by the sign formula, with continuous
extension to the endpoints. In particular \(\Xi\) is convex entrywise
even on nonsymmetric cross products.

\begin{lemma}[Matrix comparison]\label{le:trial}
Let \(Q\) be an absolutely continuous path in the symmetric entrywise
cube from zero to \(P\), with \(U=\nabla\Xi(Q)\) absolutely continuous
and nondecreasing in positive semidefinite order.
Start at any \(A_0\succ0\) and take
\(\dd A=\alpha\dd U\) for a bounded nonnegative nondecreasing rate.
Then
\begin{equation}\label{eq:trial}
   2\limsup \E\max_{T^\top T=P}g(T)
                \le\int\tr(A\dd Q+A^{-1}\dd U).
\end{equation}
The maximum concentrates. The bound also holds for twice any constant
sum attainable up to arbitrarily small error with Grams arbitrarily
close to \(P\), with probability bounded below for each error on a
common subsequence.
\end{lemma}

\begin{proof}
The actual sample maximum is \(k/\sqrt d\)-Lipschitz in the generating
independent Gaussian inputs, by summing the marginal bounds.
The absolute supremum of \(H_X\) has bounded expectation. Its expected
modulus at distance \(b<1/2\) is at most \(Cb\sqrt{\log(C/b)}\).
Indeed a difference of absolute projections is bounded in absolute
value by the absolute projection on the difference. After centering
and summing, increments are sub-Gaussian with scale
\(C\|v-w\|/\sqrt d\). Take nets of size \((C2^j/b)^d\) at meshes
\(2^{-j}b\), sum the expected maxima of increments to the preceding
level, and include pairs at distance at most \(3b\) on the coarsest
net. One fixed point and a fixed starting mesh give the supremum bound.
The same estimates hold for the matching Gaussian process.
A list with Gram \(P'\) can be written \(R\sqrt{P'}\) with an
orthonormal frame \(R\) by completing the polar factor. Replace it
by \(R\sqrt P\). The modulus gives a vanishing expected error uniformly
as \(P'\to P\). More precisely the supremum over a fixed Gram window
also concentrates with the same Lipschitz constant. Positive probability
at that fixed window first gives a lower bound on its expectation.
Then shrink the window, so no comparison of the error with the event
probability is needed.

\lead{Replacement of the sample.}
For the upper bound on the expected maximum of the \emph{sum} of
the \(k\) gains we can use the maximum of \(Z(T)/d\), up to \(o(1)\),
where the centered Gaussian field has covariance
\[
              \E Z(T)Z(W)=d\,\Xi(T^\top W).
\]
For clarity, use a fixed internal net of mesh \(b\) in the set
\(T^\top T=P\) with size at most \((C/b)^{kd}\).
The sum of gains times \(\sqrt d\) is a sum of independent centered
joint row fields divided by \(\sqrt n\). Their average covariance
is precisely~\eqref{eq:cov} with the actual type frequencies.
Use the log sum of exponentials divided by its temperature parameter
\(\lambda=B\sqrt d\) for these net values. After division by \(\sqrt d\)
the smoothing error is \(O(\log(C/b)/B)\). Replace one joint row at a
time by a Gaussian field matching its first two moments. Given all other
rows, the third derivative of the smooth maximum in the direction of
the row values \(Y_T\) at displacement \(0\le t\le1/\sqrt n\) is bounded
by \(C\lambda^2\) times the tilted mean of \(|Y_T|^3\).
For the initial exponential weights \(w_T\) this mean is at most
\[
       \left(\sum_T w_T |Y_T|^3 e^{\lambda tY_T}\right)
       \left(\sum_T w_T e^{-\lambda tY_T}\right).
\]
Use Jensen for the reciprocal normalizer. The expected product is
bounded at fixed \(B\) by Cauchy--Schwarz and uniform sub-Gaussian
tails since \(\lambda t\le B\eta\). Taylor's formula gives a total
normalized error \(O_B(\eta)\). Rounding changes \(\Xi\) by \(O(1/n)\),
and hence the normalized smooth maximum in expectation by \(O(B/n)\),
by Gaussian differentiation and the soft maximum Hessian. Take
dimension first, then \(B\to\infty\), then \(b\downarrow0\), using
the modulus estimates. Here all implicit constants may depend on \(k\).

\lead{Interpolation.}
Subdivide the path with \(Q_0=0,Q_l=P\). Write \(U_i=\nabla\Xi(Q_i)\)
and take \(0<\alpha_1\le\cdots\le\alpha_l\),
\(A_i=A_{i-1}+\alpha_i\Delta U_i\), where \(\Delta\) denotes the
increment from the preceding point. Each increment of \(U\) is
positive semidefinite by assumption. Take independent Gaussian
matrices \(B_i\) with \(d\) independent rows of covariance \(\Delta U_i\),
independent of \(Z\). At parameter \(\beta>\alpha_l\) take the smooth
maximum on the same net of
\[
      \sqrt t\,Z(T)+\sqrt{(1-t)d}\sum_i B_i:T,\qquad
                B:T=\tr(B^\top T).
\]
Call it \(Y_l\). For \(i=l,\ldots,1\) set
\(Y_{i-1}=\alpha_i^{-1}\log \E_{B_i}e^{\alpha_i Y_i}\).
Write \(\alpha_0=0,\alpha_{l+1}=\beta\) and
\(L_i(R)=\Xi(R)-R:U_i\). Then
\begin{equation}\label{eq:guerra}
  \frac2d\frac{\dd}{\dd t}\E Y_0
   =\beta L_l(P)-\sum_{i=0}^l(\alpha_{i+1}-\alpha_i)
                         \E_i L_i(T^\top W).
\end{equation}
Here the two draws share \(Z,B_1,\ldots,B_i\), continuing independently
after that prefix. Each level uses density
\(\exp(\alpha_i(Y_i-Y_{i-1}))\) against its Gaussian law, followed by
the exponential weights on the net.

To verify the formula, let \(m_i\) be the conditional probability
vector of the terminal choice through level \(i\).
A shift of the terminal data differentiates \(Y_i\) to \(m_i\).
The Hessian of a log exponential average equals the mean Hessian
plus the level parameter times the covariance of the gradients.
For variation of the covariance of the field at level \(j\), Gaussian
differentiation therefore pairs half its derivative with the weighted
expectation of \(\nabla^2Y_j+\alpha_j m_jm_j^\top\), including \(j=0\)
for \(Z\). Expanding the Hessian gives
\[
       \beta\E\diag(m_l)
       -\sum_{i=j}^l(\alpha_{i+1}-\alpha_i)\E[m_i m_i^\top]
\]
under the successive weights. For each split \(i\), the covariance
derivatives through \(i\) sum to \(dL_i(T^\top W)\). This gives
\eqref{eq:guerra}. All derivatives at interior times are justified
by finiteness of the net and Gaussian exponential moments.

With \(\Theta(Q)=Q:\nabla\Xi(Q)-\Xi(Q)\), convexity gives
\(L_i(R)\ge-\Theta(Q_i)\), with equality at the terminal self product.
Thus~\eqref{eq:guerra} is bounded above by
\(-\sum_i\alpha_i\Delta\Theta(Q_i)\).
At zero, for \(B=\sum_iB_i\), use
\[
     2\sqrt d\,B:T\le d\tr(A_l P)+\tr(B A_l^{-1}B^\top).
\]
Integrating the quadratic in each eigenvalue against \(B_i\) replaces
\(A_i\) by \(A_i-\alpha_i\Delta U_i=A_{i-1}\succ0\), adding
\(d\,\Delta\log\det A_i/(2\alpha_i)\). At one the smooth maximum
dominates the ordinary maximum. Integrate, let \(\beta\to\infty\)
to remove the normalized log net size term, then send the mesh of
the net to zero. The resulting bound is
\[
          \tr(A_l P)+\sum_i
          \big\{\alpha_i^{-1}\Delta\log\det A_i
                           -\alpha_i\Delta\Theta(Q_i)\big\}.
\]
Refining the path subdivision gives~\eqref{eq:trial}. Indeed the log
determinant quotients give \(\int\tr(A^{-1}\dd U)\) by the mean-value
theorem for the log determinant, and \(\dd\Theta=Q:\dd U\) gives the other term by parts.
One may first add a small positive constant to the rate and then
remove it. The path derivatives are integrable even at one.
\end{proof}
\section{Finding the optimal curve}\label{sec:shoot}

We prove Theorem~\ref{th:shot}. Assume \(\rho<1\), \(0<r<1\).
On the triangle \(0\le y\le x<1\) let \(c=1-M(y)/L(x)\).
Then \(1-\rho\le c\le1\).

\lead{Existence of shots.}
Put \(R_\pm=\sqrt{(1\pm u)(1\pm(1-c)u)}\).
Differentiation gives
\[
 \ell_{uu}=\frac{c^2}{8}(R_+^{-3}+R_-^{-3}),\qquad
 \ell_c=\frac u4\left(\sqrt{\frac{1+u}{1+(1-c)u}}-
                       \sqrt{\frac{1-u}{1-(1-c)u}}\right).
\]
Thus \(\ell_u\) increases strictly from zero to infinity on
\([0,1)\), uniformly at the ends over this range of \(c\).
Also \(\ell_u\ge(1-\rho)^2 u/8\) and \(0\le\ell_c\le C_\rho u^2\),
the latter by rationalizing the difference.
Equation~\eqref{eq:shot} has a smooth local solution with \(0<u<1\).
While \(y\le R<1\),
\[
              0\ge j'=-\ell_c M'(y)/D(x)\ge-C_{\rho,R}j .
\]
This gives continuation and continuous dependence on every compact
prefix, since \(y\le x\). The endpoint map is continuous too, as
\(|y(1)-y(x)|\le1-x\). Small initial prices force the slopes to zero.
Large ones force the slopes to one on each compact prefix. Every
finite positive price gives \(0<y(1)<1\), and
\(u=O_\rho(j_0/D(x))\to0\) at one. Thus at least one shot reaches \(r\).
\lead{Convexity in the inverse variables.}
Let $s=y$ and write $x=x(s)$, $p=x'(s)\ge1$. The objective for strictly increasing piecewise smooth curves with positive slope becomes the integral over $0<s<r$ of
\[
 F(s,x,p)=\tfrac14D(x)\big\{
        (\sqrt{p-1+c}-\sqrt{p-1})^2+
        (\sqrt{p+1-c}-\sqrt{p+1})^2\big\},\quad c=1-M(s)/L(x).
\]
For fixed $s$, this is strictly convex in $(x,p)$ on $s\le x<1$, $p>1$. To verify this write either summand without the multiplier as
$\phi(t,c)=(\sqrt{t\pm c}-\sqrt t)^2$, $t=p\mp1$ respectively. It is convex homogeneous of degree one, $\phi_{tt}>0$, $\phi_c>0$, and
\[
   \frac{\phi_t^2}{\phi_{tt}}
       =\frac{2\phi\sqrt{t(t\pm c)}}{(\sqrt t+\sqrt{t\pm c})^2}
           \le\tfrac12\phi .
\]
The Schur complement of the $pp$ entry in the Hessian of $D\phi$ is
\[
 D''\phi+D c''\phi_c+2D' c'\phi/c
                      -\frac{(D')^2}D\frac{\phi_t^2}{\phi_{tt}} .
\]
Indeed $\phi_{tc}/\phi_{tt}=-t/c$ and the Hessian determinant of $\phi$ vanishes. In the mixed term use $\phi_c+t\phi_t/c=\phi/c$ by homogeneity. Here primes hold $s$ fixed and $c=1-(\pi/2)M(s)\sqrt{1-x^2}$ has nonnegative first and second derivatives. Strict positivity follows from strict log convexity with $(\log D)''>0$.

\lead{Global optimality.}
Choose a shot ending at $r$. Along its inverse $F=p f(x,s,1/p)$. Thus
\[
 F_p=f-u j<0,\qquad
              \frac{\dd}{\dd s} F_p=F_x,\qquad F_p(r-)=0 .
\]
The derivative uses~\eqref{eq:shot}, and the boundary value follows from $0\le f\le uj$ with $u\to0$ and $j$ bounded. For a competing inverse path with the same endpoints integrate the tangent inequality from convexity. The two linear terms cancel by parts, since $F_p$ is bounded, increasing to zero ($F_x\ge0$), and the paths have the same initial value. One can integrate first up to $r-\epsilon$ and pass to the limit. The boundary product tends to zero by boundedness of the paths and $F_p(r-)=0$. The inverse of the shot is absolutely continuous through the endpoint since its positive derivative integrates to one by taking this same limit. This proves optimality against piecewise linear forward curves with slopes strictly between zero and one. General admissible curves follow by polygonal interpolation and mixing slightly with $y=rx$. These approximations converge uniformly with derivatives converging in $L^1$, so the costs converge by domination by $D$.

For uniqueness, at every $0<s<r$ outside the countable set of flat levels the approximating inverses converge to the inverse at that level. If this value differs from the shot, the excess over the tangent plane stays bounded away from zero at this $s$. Indeed $s\le x\le1-r+s<1$, the expression grows above the plane as $p\to\infty$ since $F_p<0$ at the shot, and strict separation extends to $p=1$ by convexity on the segment to the shot. Fatou's lemma shows that a second minimizer must therefore have the same inverse almost everywhere. This determines the continuous forward curve, for instance by the lengths of its sets of levels reached by each time. Two shots with the same terminal value would have identical initial slopes and hence identical $j_0$. A continuous injection with the stated limits is strictly increasing.

For use below, the minimum loss is nondecreasing in its endpoint.
Cap any admissible curve at a lower endpoint. The part made constant
now costs zero. The endpoint cases have explicit minimizers as above.
If a sequence of curves converges uniformly with the derivatives
converging in \(L^1\), the costs converge by truncating near one
and using the integrable bound \(D\).
\section{A common rate for both eigenvalues}\label{sec:rate}

The Gaussian bound in Section~\ref{sec:upper} uses a matrix path with a
single nonnegative, nondecreasing rate. To see how this requirement
arises, form the two matrices
\[
 Q=\begin{pmatrix}x&y\\y&x\end{pmatrix},\qquad
 U=\begin{pmatrix}K(x)&K_\rho(y)\\K_\rho(y)&K(x)\end{pmatrix}.
\]
In the normalized sum and difference basis the eigenvalues of their
derivatives are \(q_\pm=1\pm u\) and \(z_\pm=L\pm Mu\), respectively.
Here \(u=y'\), \(L=L(x)\), \(M=M(y)\), and primes on \(L,M\) denote
derivatives in their own arguments. The common eigenbasis also
diagonalizes every matrix used below.

We need to minimize a sum of terms
\(a_i q_i+z_i/a_i\), \(i=+,-\), subject to the rate constraint.
The pointwise best prices are \(a_i=\sqrt{z_i/q_i}\).
The following fact makes all these choices compatible.

\begin{lemma}\label{le:rate}
On a shot from Theorem~\ref{th:shot} there is a nonnegative
nondecreasing function \(\alpha\) on \([0,1)\) such that
\[
          a_i'=\alpha z_i,\qquad i=+,- .
\]
\end{lemma}
\begin{proof}
Since \(f=D-\tfrac12\sum_i\sqrt{q_i z_i}\), the price and its derivative
satisfy
\[
 -4j=a_+-a_-+M(1/a_+-1/a_-),\qquad
 -4j'=uM'(1/a_+-1/a_-).
\]
Differentiate the first identity and cancel the second one. The result
is \(a_+'(1-M/a_+^2)=a_-'(1-M/a_-^2)\). The parentheses equal
\((L-M)/z_i\) with \(L>M\), proving the common rate identity.

Put \(v_i=q_i'\), so \(v_\pm=\pm u'\). Differentiating \(a_i^2 q_i=z_i\)
gives
\begin{equation}\label{eq:rateeq}
          (a_i^2-M)v_i=L'\pm M'u^2-2\alpha a_i^3 q_i^2 .
\end{equation}
Multiply by \(q_i\) and sum. The left side vanishes because
\((a_i^2-M)q_i=L-M\). Write \(N_k=\sum_i(a_iq_i)^k\). Then
\begin{equation}\label{eq:rate}
             \alpha N_3=L'+M'u^3\ge0,\qquad N_2=2(L+Mu^2).
\end{equation}
Differentiate the first identity once more. Using
\(N_3'=3\alpha N_4+3\sum_i a_i^3q_i^2 v_i\) and summing
\eqref{eq:rateeq} against \(v_i\) gives
\[
 \alpha' N_3=L''+M''u^4-3\alpha^2 N_4
                           +\tfrac32\sum_i(a_i^2-M)v_i^2 .
\]
The last term is nonnegative. For \(B(t)=h(1-g^2t^2)^{-1/2}\)
one has \(BB''-3(B')^2=h^2g^2/(1-g^2t^2)^2\).
Thus Cauchy--Schwarz for \(L,M\) gives
\[
 (L''+M''u^4)(L+Mu^2)\ge3(L'+M'u^3)^2 .
\]
When \(M\equiv0\) use just the diagonal term.
Finally \(N_2N_4\le2N_3^2\), by bounding \(N_2\) by twice the larger
squared term and \(N_4\) by the larger term times \(N_3\).
Substitution of~\eqref{eq:rate} proves \(\alpha'\ge0\).
\end{proof}

For zero overlap the path \(y=0\) gives both prices \(D\), with
\(\alpha=D'/D^2\) nondecreasing by the same curvature calculation.
At the remaining endpoints it will suffice to use the single-sample
bound or take a limit of interior overlaps.

\subsection{Applying the comparison}
For a pair the diagonal potentials are \(\chi\), and the off-diagonal
potentials are \(\rho\chi(y)\) or \(\chi(\rho y)\).
This gives the claimed gradient \(U\). Fix oriented overlap
\(0\le s<1\), \(\rho<1\), and use the path to \(s\) above.
Its derivatives are integrable since \(|M u|\le L\).
Use the initial prices \(a_i(0)\) from Lemma~\ref{le:rate} and its
rate capped at a constant. As the cap grows the entries of \(A\)
in the common basis increase to \(a_i\) at each interior point.
The two terms of the integrand for index \(i\) are dominated respectively
by \(\sqrt{q_i z_i}\) and \(z_i/a_i(0)\), both integrable.
Dividing~\eqref{eq:trial} by four now bounds the limiting average by
\[
       \frac12\int_0^1\sum_{i=+,-}\sqrt{q_i z_i}\dd x
                           =V-\loss_\rho(s).
\]

\lead{From fixed overlap to a threshold.}
At \(s=1\) perturb the second vector toward an orthogonal direction
to reach \(s'<1\). The change in gain vanishes as \(s'\uparrow1\)
by the modulus. Every admissible curve to \(s'\) satisfies
\(\|y-x\|_\infty\le1-s'\) and \(\|1-y'\|_1=1-s'\), so the integrals
converge to the one for \(y=x\). For any two overlaps \(s,t\) a
rotation in the plane of the directions changes the second by distance
at most \(|\arccos s-\arccos t|\), using an extra direction at
coincidence. Take a finite grid in angle for \(s\ge r\), apply the
bound and monotonicity of loss there, then refine the grid using
the modulus. This also covers constraints relaxed by \(o_p(1)\)
in angle by rotating back to the threshold. For \(\rho=1\) the
one-sample upper bound \(V\) suffices. To obtain it, use the result
just proved at \(\rho=0,r=0\) on two independent samples. Their
maxima have the same mean and concentrate, and one can maximize
each separately.
\section{Attaining both scores with products}\label{sec:algorithm}

The forward and transpose requests use a common right frame, even
though the two data sets differ. We describe the construction for
any fixed admissible curve, including the endpoint curves.

\lead{One stack of independent rows.}
Let \(W\) have \(2n\) independent standard normal rows, grouped into
pairs. Its first half is \(X_1\). With correlated entries and
\(\rho<1\) take the second half to be
\((X_2-\rho X_1)/\sqrt{1-\rho^2}\).
For shared rows, after alignment, take \((I-S)X_2+SE\), with \(S\)
the diagonal mask of common positions and \(E\) an independent Gaussian
matrix fixed throughout. Use this all-common mask also for entry noise at \(\rho=1\). Expose \(E\)
to the procedure only through the simulated replies. Each product by
\(W\) or \(W^\top\) uses at most two products on the original matrices.
In particular a transpose reply combines the two left coefficient
vectors before querying \(X_1^\top\).

In a row pair the observed rows are combinations of the stack rows
with unit coefficient vectors \(c_1,c_2\in\R^2\).
Take \(c_1=(1,0)\). For entry noise \(c_2=(\rho,\sqrt{1-\rho^2})\).
In the other model \(c_2\) is the first or second coordinate vector
according to the mask. When taking population expectations let the
group have its limiting frequency.

\lead{Assigning the increments.}
For \(J\ge2\) equal cells of \([0,1]\) set
\[
      B_i=(\Delta_i Q)^{1/2},\qquad F_i=(\Delta_i U)^{1/2},
                         \qquad i=1,\ldots,J.
\]
These are symmetric positive semidefinite square roots since
\(1\pm y'\ge0\) and \(L\pm My'\ge0\). Stack the \(B_i\) vertically
in \(B\), so \(B^\top B=P\) at the target \(r\).
We will output \(T=RB\) for an orthonormal right frame \(R\) of
\(2J\) columns.

For a generic row pair take two independent standard normal vectors
\(g_1,g_2\) of length \(2J\). Define the two vector-valued signs
\[
     h_a=c_a\sign\left(\sum_{\ell=1}^2 c_{a,\ell}
                         g_\ell^\top B_{\cdot a}\right),\qquad a=1,2.
\]
Let \(h_{i,a}\) be their conditional expectations given the group and
the first \(i\) two-coordinate blocks of each Gaussian vector.
Then \(h_{0,a}=0\) and
\begin{equation}\label{eq:prefix}
          \E h_{i,a}^\top h_{i,b}=U(i/J)_{ab}.
\end{equation}
Indeed complete the two Gaussian tails independently. The conditional
copies of the terminal scalar arguments have unconditional correlation
\((c_a^\top c_b)Q(i/J)_{ab}\) given the group. The sign formula
introduces \(K\) of this quantity. The outer vector pairing contributes
a second factor \(c_a^\top c_b\) outside \(K\). Averaging over groups
gives precisely~\eqref{eq:models}.

The two innovations \(h_{i,a}-h_{i-1,a}\) at a block have Gram
\(F_i^2\) and are orthogonal to all earlier innovations in the space
with inner product \(\E f^\top g\).
Choose an orthonormal pair of functions at block \(i\), measurable
from that prefix and independent row randomness, so the innovations
have coefficients \(F_i\) in this pair. This is possible even at
rank loss. Map the columns of \(F_i\) isometrically to the innovations
and extend the isometry by fresh centered bounded independent functions
in unused dimensions. The resulting functions over all blocks are
orthonormal and their pairings with the terminal signs equal the
corresponding rows of \(F_i\). They are bounded for fixed \(J\)
and continuous in the Gaussian coordinates except on finitely many null
hyperplanes. Indeed each conditional sign is a Gaussian distribution
function of a linear form, or a sign if the remaining variance is zero.

\lead{The actual queries.}
Begin with a deterministic orthonormal right pair. At block \(i<J\)
query \(W\) on the new right pair. Evaluate the two functions for
block \(i\) on every row pair, substituting the forward replies for
the Gaussian coordinates in the prefix and using independent auxiliary
randomness across rows. Divide by \(\sqrt n\) and orthonormalize
off the previous left frame, then within the pair. Query \(W^\top\)
on the new left pair. Project each transpose reply off the right frame
through block \(i\), divide by \(\sqrt d\), and orthonormalize this pair
for the next right block. On a degeneracy use arbitrary orthonormal
completions. The last right block is used without a further forward
request. The Gram of the output is exactly \(P\), even at \(r=1\).
The cost is at most \(8(J-1)\) sample products.

\lead{What the replies contain.}
We give the estimates because a term smaller than the main Gaussian
part of a reply supplies the entire gain. Keep the left frame \(Y\)
and right frame \(R\) in order of exposure. Given products through
any stage, the unexplored block on their orthogonal complements is
standard Gaussian in orthonormal coordinates. This follows inductively
by splitting off the next fixed directions conditional on the history,
using independence of orthogonal Gaussian coordinates. Thus the two
scaled projected transpose columns at block \(i\), collected in \(C_i\),
have the conditional law of fresh standard normal columns projected
off the current right frame and divided by \(\sqrt d\).
Their Gram tends to identity. Orthonormalize by the polar factor,
so that \(C_i^\top R_{i+1}\to I_2\) in probability. Here \(R_j\)
denotes right block \(j\). All other right blocks are orthogonal
to \(C_i\) by construction with probability tending to one.

For each new right direction \(v\), expose
\[
     Wv=\sqrt d\sum_{i\ {\rm earlier}}Y_i C_i^\top v
                              +(I-\Pi_Y)G_v ,
\]
where \(Y_i\) is left block \(i\), \(\Pi_Y\) projects on earlier
left columns and \(G_v\) is a fresh standard normal vector.
Indeed the earlier left coefficients follow from their transpose
replies since \(v\) is orthogonal to the previous right columns.
We may expose the final pair for analysis alone. At fixed \(J\)
the projected-away parts of the \(G_v\)'s have norm \(O_p(1)\).
Writing \(G\) for their independent full columns gives
\begin{equation}\label{eq:expose}
     WRB=GB+\sqrt d\sum_{i<J}Y_i B_{i+1}+o_p(\sqrt d)
\end{equation}
in Frobenius norm. Each forward reply differs from its Gaussian
column by \(O_p(\eta)\) in norm divided by \(\sqrt n\).

The functions evaluated on the ideal Gaussian prefixes satisfy the
law of large numbers in each group. The substitution of the replies
costs \(o_p(1)\) in normalized row norm. Indeed discard a small strip
around each discontinuity and the complement of a large compact set,
then use uniform continuity and the small mean squared perturbation.
Boundedness controls the discarded fraction. Thus before normalization
the scaled left columns have Gram tending to identity, and successive
orthogonalization changes them by \(o_p(1)\) in ordinary Euclidean
norm. In particular their inner products with the terminal vector
signs divided by \(\sqrt n\) converge to the rows of \(F_i\).

\lead{Reading the gains.}
For sample \(a\) apply the rowwise contraction by \(c_a\) to column
\(a\) in~\eqref{eq:expose}. The leading terms are independent standard
normals across the \(n\) pairs. Their centered absolute mean divided
by \(\eta\) is \(O_p(1/\sqrt d)\). The middle term has root mean
square \(O_p(\eta)\). The first-order expansion of absolute value
has negligible mean remainder at scale \(\eta\). A change of sign
requires a point in a fixed strip about zero or a perturbation larger
than the strip width. The affected fraction therefore vanishes by
shrinking the strip after dimension, and the absolute error is bounded
by twice the perturbation there. Apply Cauchy--Schwarz. The last
error in~\eqref{eq:expose} is negligible by Lipschitz continuity.
Consequently the gains converge to the two diagonal entries of
\[
                       \sum_{i<J} F_i B_{i+1}.
\]
These are equal since the matrices share the sum and difference
eigenvectors. As \(J\to\infty\) each tends to
\(\tfrac12\int_0^1\sum_\pm\sqrt{q_\pm z_\pm}\dd x\).
Indeed the cell averages of each eigenvalue derivative converge in
\(L^1\), also after translation by one cell with zero extension.
Their square roots converge in \(L^2\).
Choosing \(J\) to grow sufficiently slowly subject to the cap proves
attainment for every fixed curve, in particular an optimizer.
\section{What the common rows buy without pooling}\label{sec:shared}

We prove Theorem~\ref{th:shared} first for opposite sites. For
\(0<r<1\), \(\rho<1\), the function
\[
      K(x)-\rho K(r)-(x-r)L(x)
\]
is positive at \(r\), strictly decreasing thereafter and tends to
minus infinity. This proves existence and uniqueness of \(s\)
in~\eqref{eq:common}. The root tends to zero as \(r\downarrow0\)
by strict convexity of \(K\) on the positive axis. As \(r\uparrow1\)
the product \((s-r)D(s)\) vanishes since its square is at most \(s-r\).
Thus \(G_\rho\) has the stated continuous extension. Implicit
differentiation gives
\begin{align}
 (s-r)L'(s)\partial_r s&=L(s)-\rho L(r),\nonumber\\
 \partial_r G_\rho(r)&=-\frac{(D(s)-\sqrt\rho D(r))^2}{2D(s)}<0 .
 \label{eq:strict}
\end{align}

\subsection{Replicating a conditional output}

Given any pair of procedures, condition on the shared rows and all
coins. Call this information \(\mathcal H\). The two answers \(v,w\)
are now independent. Choose a measurable ordered orthonormal eigenbasis
of
\[
               \E[vv^\top+ww^\top\mid\mathcal H]
\]
in decreasing eigenvalue order, resolving ties by projecting coordinate
vectors and applying Gram--Schmidt. The trace is two. Record the
coefficients of each output in this basis, padded with zeros, and its
gain. Along any subsequence take a further weak limit in the coordinate
topology by tightness. A limiting mark \((x,z)\) has
\(\sum z_i^2\le1\). For every pair of independent conditional copies
of either type the limiting overlap is \(\sum z_i z'_i\) almost surely.
Indeed the conditional expected square of the tail inner product
after \(m\) coordinates is at most \(2/(m+1)\). Use the operator norm
of one conditional second moment on the tail and the trace bound one
of the other. This proves the assertion also for any fixed number of
copies, by taking joint limits.

Take any point \((x,z)\) in the norm support of the limiting law for
one procedure, and set \(r_0=\|z\|^2\). This support has full measure
since the coefficient space is separable and norm balls are coordinate
measurable. For \(k\) independent copies conditional on \(\mathcal H\),
the probability that all marks belong to a fixed cylinder is at least
the \(k\)-th power of the marginal probability, by Jensen. At any
fixed radius, balls about the finite prefixes of \((x,z)\), including
the gain, have limiting lower probability bounded away from zero
uniformly in the prefix length, by the mass of a smaller norm ball.
Pass to closed cylinders in any joint limit and intersect over the
prefixes. The overlap identity then shows that simultaneous gains near
\(x\) and Gram near
\[
                 P=(1-r_0)I_k+r_0{\bf1}{\bf1}^\top
\]
occur with positive limiting lower probability at every tolerance.
Here and below one can first take a subsequence realizing the liminf.

\subsection{Two time intervals in the comparison}

Write \(r=r_0\). We show \(x\le G_\rho(r)\).
At zero this follows from the one-sample upper bound. For \(0<r<1\)
use Lemma~\ref{le:trial} on the \(k\) copies. On a path with diagonal
\(t\) and off-diagonal \(y\), the gradient has diagonal \(K(t)\)
and off-diagonal \(\rho K(y)\). Use \(y=\min(t,r)\). There are two
eigenspaces, the common line and its orthogonal complement of
dimension \(k-1\). The derivatives of the two paths on these spaces are
\[
\begin{array}{c|cc|cc}
 &Q'_+& Q'_-& U'_+&U'_-\\ \hline
 t<r& k&0& b_k L(t)&(1-\rho)L(t)\\
 t>r& 1&1& L(t)&L(t)
\end{array}
 \qquad b_k=1+(k-1)\rho .
\]
Take \(g=D'/L\), nonnegative increasing by the curvature calculation
in Lemma~\ref{le:rate}. Start the two prices at
\(\sqrt{b_k/k}\,D(0)\) and \(D(s)\). Take the rate to be
\[
 \alpha_k(t)=
 \begin{cases}
       g(t)/\sqrt{k b_k} & t\le r,\\
       g(r)/\sqrt{k b_k} & r<t<s,\\
       g(t)&s\le t<1 .
 \end{cases}
\]
It is nondecreasing. First cap it above a large value, then remove
the cap at fixed \(k\) by dominated convergence. Each price grows
at most as a constant times \(1+D(t)\) with positive lower bound
at fixed \(k\).

Up to \(r\), the common price is exactly
\(\sqrt{b_k/k}\,D(t)\). After division of~\eqref{eq:trial} by \(2k\)
this line contributes \(\sqrt{b_k/k}\,I(r)\) there and \(o(1)\)
thereafter as \(k\to\infty\). Indeed its reciprocal is \(O(\sqrt k)\)
even for \(\rho=0\), and its price is \(O_r(1+D)\) with \(s\) fixed.
The other price is \(D(s)+O_{r,s}(k^{-1/2})\) through \(s\),
then \(D(t)+O_{r,s}(k^{-1/2})\). The contribution of the \(k-1\)
directions tends to
\[
 \tfrac12\left((s-r)D(s)+\frac{K(s)-\rho K(r)}{D(s)}\right)
                +V-I(s).
\]
Here the initial gradient weight \((1-\rho)K(r)\) has been retained.
Using~\eqref{eq:common} proves the bound.
For \(r=1\) use \(y=t\) throughout with the first rate and initial
common price above, and give the complementary space an arbitrarily
large initial price. There is no complementary \(Q\) increment,
so its contribution vanishes as this price grows. This gives
\(x\le\sqrt\rho V\) after \(k\to\infty\).

For the original two limiting marks use
\(|\langle z,z'\rangle|\le\max(\|z\|^2,\|z'\|^2)\).
The mark with greater squared length bounds the smaller gain by
\(G_\rho\) at that length. Strict decrease and continuity prove
the upper bound at every threshold by subsequences.

\subsection{Separate procedures attaining the bound}

Use a grid \(0=t_0<\cdots<t_J=1\) containing \(t_m=r\) and \(s\),
first for \(0<r<1\). In one sample use the scalar version of
Section~\ref{sec:algorithm}, with one new right direction per block,
output coefficients \(\sqrt{\Delta_i t}\), and the row group as an
extra argument. Thus the terminal sign in the ideal model is
\(h=\sign(\sum_i\sqrt{\Delta_i t}\,g_i)\) for independent standard
normals. Its conditional means \(h_i\) through slot \(i\) have squared
norms \(K(t_i)\), with orthogonal increments. Each transpose function
\(f_i\) must be measurable from that prefix and the group, with
independent auxiliary randomness allowed. We prescribe its pairing
\(z_i=\E f_i h\) for \(i<J\).

For \(i<m\) use
\[
     f_i=\frac{\1_{\{\mathrm{shared}\}}(h_i-h_{i-1})}
                      {\sqrt{\rho\Delta_i K}},\qquad
     z_i=\sqrt{\rho\Delta_i K},
\]
where \(\Delta_i K=K(t_i)-K(t_{i-1})\), assuming \(\rho>0\).
These are orthonormal. Share the start and tie breaks for the first \(m\)
right directions. Orthogonalize and, on degeneracy, complete early transpose
inputs on shared rows alone. These suffice eventually at fixed \(\rho>0\).
Masked forward entries, early transpose replies and right-frame completions
agree. Each analyst keeps the private entries, which may differ.
For \(\rho=0\) take a deterministic orthonormal prefix instead, query
it forwards, and omit the early transpose requests and functions.

Take \(z_m=0\). For \(m<i<J\) take \(z_i=\sqrt{\Delta_i B}\) with
\[
 B(t)=
 \begin{cases}
      (t-r)L(s)& r\le t\le s,\\
      K(t)-\rho K(r)&s\le t\le1 .
 \end{cases}
\]
The pieces meet by~\eqref{eq:common}. Convexity of \(K\) puts the
tangent below the graph, so \(B(t)\le K(t)-\rho K(r)\).
Consequently \(\sum_{j\le i} z_j^2\le K(t_i)\) at each cut.
To realize the remaining functions project \(h_i\) off the earlier
ones. Its residual squared norm is \(K(t_i)-\sum_{j<i}z_j^2\)
by the tower property. A unit function with the requested pairing
exists by scaling this residual and filling any spare squared norm
with a fresh independent centered sign. Use just the latter if the
residual is zero. All functions are bounded at fixed grid and have
the same continuity properties as in Section~\ref{sec:algorithm}.

Apply the exposure proof separately to each analyst. It requires
no independence between their transcripts. Each gain tends to
\(\sum_{i<J}z_i\sqrt{\Delta_{i+1}t}\).
Use equal subdivisions separately in each of \([0,r],[r,s],[s,1]\),
refining all three. A shift by one cell within each interval has
the same \(L^1\) approximation property as before, and the finitely
many boundary cells make vanishing contributions. The limit is
\[
                 \sqrt\rho\, I(r)+\int_r^1\sqrt{B'(t)}\dd t
                              =G_\rho(r).
\]
There are at most \(4(J-1)\) products across both inputs. Choose
the refinement to diverge sufficiently slowly.

The common prefix carries squared norm exactly \(r\). Conditional
on the shared observations and the common coins, the two remainders
are identically distributed and independent, orthogonal to this
prefix. Their expected inner product is nonnegative. Thus the
expected signed overlap is at least \(r\). By~\eqref{eq:strict} and
the upper bound already proved, the probability that its absolute
value exceeds \(r+\eps\) tends to zero for every \(\eps>0\).
Boundedness now forces convergence to \(r\) in probability.
At \(r=0\) use identical single-sample procedures attaining \(V\)
and the same strict upper bound. At one use only the shared rows,
giving the factor \(\sqrt\rho\) by normalization and negligible gain
from the independent private rows. With no shared rows use a fixed
direction. This proves the separate shared-row law for opposite sites.
\section{What a second input can see}\label{sec:visible}

We turn to separate access with entry noise. The conditional argument
for a common block of data no longer applies. Instead we identify
the coefficients that can survive on any second input at fixed
correlation in \((-1,1)\). We write \(h=D\) for the scalar weight,
use \(u=\eta\) for the sample scale, and extend \(H_X\) to the unit
ball by centering at \(\mu\|v\|\). The modulus and tightness in
Section~\ref{sec:upper} apply unchanged on any fixed ball.
\subsection{Concentrating inner products}

Take the input entries as independent Gaussian coordinates. Write
\(I_j(A)\) for a homogeneous Hermite chaos with symmetric kernel \(A\)
on \(j\) input slots and possibly one additional output index.
Our normalization is \(\E\|I_j(A)\|^2=j!\|A\|_F^2\). The product rule
contracts all possible partial pairings between factors, leaving a
symmetrized kernel on unpaired slots. A pairing between inputs of
correlation \(t\) has factor \(t\). The term with no pairs is the
Wick product, denoted by \(\diamond\). These facts follow by multiplying
the generating functions \(\exp(\langle x,y\rangle-\|y\|^2/2)\).
For fixed degree, all fixed moments of the norm are bounded by the
corresponding power of the \(L^2\) norm times a constant. For scalar
polynomials this follows for even moments by the product rule and
the Frobenius bound on each contraction. For vectors use the triangle
inequality in \(L^p\) on the sum of squares.

Call a sequence of homogeneous vector chaoses of bounded second moment
\emph{diffuse} if every flattening of the kernels from a nonempty subset
of input slots to the remaining slots and the output index has operator
norm tending to zero. This includes the flattening from all inputs to
the output. Deterministic vectors qualify at order zero.

For two diffuse vectors \(U,V\) of fixed orders \(j,k\),
\begin{equation}\label{eq:gram}
 \langle U(X),V(X')\rangle
  =\1_{\{j=k\}}t^j\,\E\langle U(X),V(X)\rangle+o_{L^2}(1)
\end{equation}
at any correlation \(-1\le t\le1\). Indeed a nonconstant term in the
product rule has a free slot on at least one side. Flatten from all
free slots on that side to the contracted slots, including the output.
The contraction has Frobenius norm at most the vanishing operator norm
times the other kernel's bounded Frobenius norm. Unpaired slots on
correlated inputs can be embedded isometrically in a common Gaussian
space before symmetrization.

\begin{lemma}\label{le:detect}
Suppose \(\|W(X)\|\le1\) and every diffuse vector \(U\) of every fixed
order on every subsequence satisfies
\(\E\langle W,U\rangle^2\to0\). The same holds for all vector
polynomials of bounded degree and bounded second moment.
\end{lemma}
\begin{proof}
Proceed by induction on homogeneous order. At order zero there is nothing
to prove. If the assertion fails at order \(j\), consider all subsequences
and order-\(j\) vectors \(P\) with
\(\E\langle W,P\rangle^2\to1\) and \(\E\|P\|^2\) tending to a finite
limit. This class is nonempty by rescaling. Minimize the latter limit.
It is at least one and the infimum is attained by a diagonal subsequence,
choosing one increasingly accurate pair of moments at a time.

The minimizing sequence must be diffuse. Otherwise, on a further
subsequence a flattening gives unit singular tensors on a positive number
of input slots and on the remaining slots with the output. They can be
taken symmetric in their respective input slots. Their Wick product
\(Y\) is a vector of order \(j\), with bounded second moment and
\(|\E\langle P,Y\rangle|\) bounded away from zero by the chaos isometry.
Yet \(\E\langle W,Y\rangle^2\to0\). In the ordinary product the vector
factor has lower order, so this follows by induction and truncation of
the scalar factor using the uniform moment bounds. All terms subtracted
to obtain the Wick product have lower order and bounded second moment.
Subtract the \(L^2\) projection of \(P\) on \(Y\). Its coefficient is
bounded by Cauchy--Schwarz and the pairing lower bound. This strictly
decreases the limiting second moment along a further subsequence while
preserving the limit one for squared pairing with \(W\), a contradiction.
Diffuseness itself contradicts the hypothesis.
\end{proof}
\subsection{Extracting the profile}

We can fix all seeds in proving the upper bounds. Otherwise a violation
of probability bounded below on a subsequence would have conditional
probability bounded below for some choice of seeds in each dimension.

\begin{proposition}\label{pr:visible}
For a finite collection of procedures, pass along any subsequence to
a further one. There is a common finite or countable family of diffuse
vectors \(U_i\) of fixed orders \(j_i\), orthonormal in the limit in
\(L^2\), with the following properties.
Record for each output \(v\) its gain and the coefficients
\(\langle v,U_i\rangle\). In any joint limiting law write these as
\((x,z)\). Then \(\sum_i z_i^2\le1\) almost surely.
For outputs on different inputs at correlation \(|t|<1\), their limiting
inner product is almost surely
\begin{equation}\label{eq:cross}
                         \sum_i t^{j_i}z_i z'_i .
\end{equation}
The limiting squared projection of an output on any span as in
Theorem~\ref{th:predict} is at most \(\sum_{j_i\le m_0}z_i^2\) almost surely.
Here one includes the inner products or projections in the joint limit.
\end{proposition}
\begin{proof}
Visit all nonnegative orders infinitely often, for instance in successive
lists \(0,\ldots,J\). At an order \(j\) consider diffuse vectors of this
order with limiting second moment one, asymptotically orthogonal in
\(L^2\) to all earlier choices. Take the supremum over further subsequences
of the limiting sum, over procedures \(v\), of \(\E\langle v,U\rangle^2\).
If there are no candidates or the supremum is zero, add nothing.
Otherwise restrict to a subsequence and keep a vector earning at least
half this supremum. Pass to a diagonal subsequence preserving all finite
limits. By~\eqref{eq:gram}, the random Gram of every fixed segment
converges to the identity. Thus the accumulated sum is bounded by the
number of procedures, using uniform integrability on each finite
segment. The successive suprema tend to zero.

Write \(\Pi_N\) for projection on the first \(N\) choices, using the
whole family if shorter. Take \(N\) growing sufficiently slowly that
the Gram error tends to zero in probability in operator norm and
\(\E\|\Pi_N v\|^2\) tends to the sum of the limiting expected squares
for each procedure. Such a choice follows by the fixed-segment
convergence. Put \(W=v-\Pi_N v\).

To apply Lemma~\ref{le:detect}, take any diffuse test \(U\) of order \(j\)
on a further subsequence. At a fixed visit to \(j\) subtract its
\(L^2\) projection on the choices of order \(j\) preceding this visit.
Call the result \(U_0\). Pass to a further subsequence to have limits
of the finitely many coefficients and second moments. The omitted
part pairs to zero with \(W\) for all large dimensions. By~\eqref{eq:gram}
the pairing of \(U_0\) with the projection of \(v\) on the earlier
choices tends to zero in \(L^2\). Indeed use Gram convergence for fixed
length, then uniform integrability. The additional projection through
\(N\) has norm at most one and expected squared norm tending to at most
the remaining tail of the accumulated sum. Its pairing with \(U_0\)
therefore has vanishing \(L^2\) cost as the visit recedes, by the fourth
moment bound. Finally \(\E\langle v,U_0\rangle^2\) is bounded in the
limit by the supremum at the visit times the limiting second moment of
\(U_0\), also if the latter is zero. Both estimates are uniform in
the visit after taking limits, since the limiting second moment of
\(U_0\) is at most that of \(U\). Taking a subsequence realizing the
limsup first proves the required vanishing.

For each fixed order let \(M\) be the entrywise chaos projection of
\(WW^\top\) on that order. If \(b=\E\|M\|_F^2\), then
\[
           \E W^\top MW=b,\qquad \E\|MW\|^2\ge b^2.
\]
Sum over the columns of the symmetric matrix \(M\). Their expected
squared norms sum to \(b\), while their expected squared pairings with
\(W\) sum to at least \(b^2\). If \(b\) stayed positive on a subsequence,
we could select one column of positive second moment with ratio
at least \(b/2\) and rescale, contradicting Lemma~\ref{le:detect}.
Thus \(b\to0\).

It follows that for any vector \(Y(X')\) of norm at most one and
\(|t|<1\),
\begin{equation}\label{eq:invisible}
                \E\langle W(X),Y(X')\rangle^2\longrightarrow0.
\end{equation}
Expand the two outer products in the orthogonal Hermite basis. The
first \(J\) orders vanish by the preceding argument, and orders above
\(J\) cost at most \(|t|^{J+1}\) by Cauchy--Schwarz and the norm bounds.
This argument includes order zero. Take \(J\to\infty\).

The marks are tight in the product topology by the modulus estimate
and the bounded second moments. Bessel's bound on each fixed segment
passes to the limit by Gram convergence. In the cross product we can
drop both residuals by~\eqref{eq:invisible}. Replacing each growing
projection by a fixed segment costs arbitrarily little in mean square
as the fixed length grows. For fixed segments~\eqref{eq:gram} gives
\eqref{eq:cross} by inversion of the two within-input Grams.
Absolute convergence follows from the squared norm bounds.

\lead{A span without any conditioning assumption.}
Let \(X(t)=\sum_{i=1}^l t_i X^{(i)}\) for independent matrices and
unit \(t\in\R^l\), \(l\ge2\). Given the matrices, the span of all
dictionary vectors at \emph{all} \(t\) has dimension at most \(C l^{m_0}\)
by expansion in monomials. For any test vector \(Y(X)\), the expected
squared norm of its projection on the dictionary at its own input is
therefore at most
\begin{equation}\label{eq:rank}
 \sqrt{C l^{m_0}\,\E\langle Y(X(t)),Y(X(s))\rangle^2}
\end{equation}
for independent uniform sphere points \(s,t\). Indeed integrate
\(YY^\top\) over \(t\), take its trace against the common projection
and use Frobenius Cauchy--Schwarz and Jensen. The square of the
Frobenius norm expands using two sphere points.

For \(Y=W\) the bound vanishes at fixed \(l\) by~\eqref{eq:invisible}
and dominated convergence. For any fixed \(Y=U_i\) of order \(j_i>m_0\)
the expected square under the root tends to
\(\E(s^\top t)^{2j_i}=O_{j_i}(l^{-j_i})\) by~\eqref{eq:gram},
bounded moments and the spherical moment formula. Now send \(l\)
to infinity. In a fixed segment only terms of order at most \(m_0\)
can therefore contribute, with squared projection at most their total
limiting squared coefficient norm. The growing-segment tail again
costs arbitrarily little. This proves the last assertion.
\end{proof}
\section{Replicating a possible answer}\label{sec:many}

Fix one procedure in Proposition~\ref{pr:visible}, and a point
\((x,z)\) in the support of its limiting mark law in \(\R\times\ell^2\).
This law is well defined since the coefficients are square summable
almost surely and norm balls are measurable in the coordinate
sigma-field. It gives its support full mass by separability. Define
\begin{equation}\label{eq:profile}
                       p_m=\sum_{i:j_i=m-1}z_i^2 .
\end{equation}
We show that \(x\le\cV(p)\). The essential step is that the same
point can be imposed on many inputs at once, even when the original
procedure has a random gain or random overlaps.

\begin{lemma}[Copies]\label{le:copies}
Let \(C\) be any positive definite \(k\)-by-\(k\) correlation matrix.
Take \(k\) versions of the data with this correlation independently at
each position. For every fixed tolerance, with probability bounded
below along the subsequence, the \(k\) gains are within tolerance of
\(x\) and the matrix of output inner products is within tolerance of
\[
                   R_*=Q+(1-a)I_k,\qquad Q=S[C],
\]
where brackets mean entrywise application.
\end{lemma}
\begin{proof}
Choose \(0<\delta<\min(1,\lambda_{\min}(C))\). Generate standard
Gaussian cores with correlation \((C-\delta I)/(1-\delta)\) and add
independent standard noises, scaling the two parts by
\(\sqrt{1-\delta}\) and \(\sqrt\delta\), respectively.

An event of one-input probability at least \(p>0\) has conditional
probability at least \(p/2\) on a set of cores of mass at least \(p/2\).
A fixed-radius enlargement of that set has mass at least \(1-1/(2k)\),
uniformly in dimension. For example distance to the set is 1-Lipschitz
and vanishes with probability at least \(p/2\). The Gaussian lower
tail bounds its mean and the upper tail then gives the assertion.
On this enlargement the conditional probability is at least
\((p/2)^2\exp(-(1-\delta)R^2/\delta)\) for enlargement radius \(R\),
by Cauchy--Schwarz on the translated Gaussian likelihood ratio.
A union bound followed by conditional independence gives a strictly
positive joint lower bound depending only on \(p,\delta,k\).

Apply this to the event that the gain and first \(N\) coefficients
lie in an open ball about the corresponding target. At fixed radius
the same \(p>0\) works for every fixed \(N\) in sufficiently large
dimensions, by the limiting mass of a smaller full-norm ball.
In any joint weak limit pass the lower bound to closed balls and
intersect the decreasing events as \(N\to\infty\).
Since \(|C_{ij}|<1\) off the diagonal,~\eqref{eq:cross} gives the desired
cross products on this event to within twice the ball radius.
The diagonal is one exactly. Choose the radius small and pass back
using open tolerances. If necessary take a subsequence realizing the
liminf of the probability before extracting the joint limit.
\end{proof}

\section{A bound that separates the orders}\label{sec:bound}

The diagonal of \(Q=S[C]\) is \(a\). The matrices \(Q\) and
\(U_*=\nabla\Xi(Q)=C\circ K[C\circ Q]\) are positive semidefinite
by~\eqref{eq:series} and the Schur product theorem. Here \(\circ\)
denotes entrywise multiplication.
Here we apply Lemma~\ref{le:trial} to the copies with a single row
type \(C\). Use the path from zero to \(Q\) along the straight line
then from \(Q\) to \(R_*\) by adding \((y-a)I_k\), \(a\le y\le1\).
On the first segment the gradient is \(C\circ K[tC\circ Q]\)
for \(0\le t\le1\). It is nondecreasing in semidefinite order by
the same positive series and absolutely continuous, including
the possible singular endpoint. On the second segment its increment
is \((K(y)-K(a))I_k\).

Take zero rate and any positive definite initial price \(B_0\) on
the first segment. On the second take \(h'/h^2\), nonnegative
nondecreasing by concavity of \(1/h\), capped at a constant.
Let the cap tend to infinity. With \(B(y)\) now denoting the
\emph{matrix} price, its capped increment lies between zero and
\((h(y)-h(a))I_k\) and tends to this latter value by \(K'=h^2\).
Dominated convergence with a constant times \(1+h+K'\), for the
spectrum of \(B_0\) in a compact subinterval of \((0,\infty)\),
gives
\begin{equation}\label{eq:complete}
  2x\le\frac{\tr(B_0Q+B_0^{-1}U_*)}k+
   \int_a^1\frac{\tr(B(y)+K'(y)B(y)^{-1})}k\dd y ,
\end{equation}
where now \(B(y)=B_0+(h(y)-h(a))I_k\).
At \(a=1\) the integral is absent.

\subsection{A cube of inputs}

Index \(k=2^N\) inputs by signs \(s\in\{-1,1\}^N\). For fixed
\(0<\tau<1\) use
\[
             C_{st}=(1-\tau)\1_{\{s=t\}}+\tau s^\top t/N .
\]
The identity term gives strict positive definiteness. Use the
orthonormal Walsh basis \(2^{-N/2}\prod_{i\in J}s_i\) of degree
\(|J|\). Give \(B_0\) an arbitrary fixed positive eigenvalue \(d_j\)
on each degree \(j\le J_0\), and baseline \(h(a)\) elsewhere, using
baseline one at \(a=1\). Only \(O_{J_0}(N^{J_0})=o(k)\) entries change.
Thus the integral in~\eqref{eq:complete} tends to \(2\int_a^1 h\).

For each fixed \(b,j\ge0\), the trace of \(C^{\circ b}\) in degree \(j\),
divided by \(k\), tends to \(\tau^b\1_{\{j=b\}}\). Indeed the diagonal
correction \((1-\tau^b)I_k\) contributes a vanishing fraction there.
Expand \((s^\top t/N)^b\) by choosing \(b\) independent uniform indices.
Each term divided by \(k\) is the orthogonal projection onto the
character of the indices used an odd number of times.
There are no repetitions except with probability at most
\(\binom b2/N\). This also handles \(b=0\).

Apply the calculation to \(Q,U_*\), whose series in \(C\) have
coefficients \(p_{j+1},q_{j+1}\) by~\eqref{eq:series}. All powers
have normalized trace one. Thus summability bounds the tails at fixed
prices. First take \(N\to\infty\), then \(\tau\uparrow1\), returning
all remaining mass to the baseline. This gives
\[
       2x\le\sum_{j\ge0}(d_j p_{j+1}+q_{j+1}/d_j)+2\int_a^1 h ,
\]
with the baseline for \(j>J_0\).
Minimize the finitely many free prices by
\(\inf_{d>0}(dp+q/d)=2\sqrt{pq}\), using limits if just one entry
vanishes. Send \(J_0\to\infty\). We obtain \(x\le\cV(p)\).

For two procedures almost surely each limiting mark belongs to its
own support. By~\eqref{eq:cross} absolute overlap is at most
\(\sqrt{S_1(\rho) S_2(\rho)}\) by Cauchy--Schwarz.
Take the profile with the larger \(S_i(\rho)\). Its gain bound also
bounds the smaller gain. For a single procedure use the projection
conclusion of Proposition~\ref{pr:visible}. Thus every subsequential
limit lies in the appropriate closed region, proving both confinement
claims.
\section{Constructing the directions}\label{sec:build}

We first realize each finitely supported \emph{probability} profile.
All polynomial orders here are fixed as dimensions grow.
Write \(s_j=p_{j+1}\), \(0\le j\le J\), with \(\sum_j s_j=1\).
Let \(Z_j\) be independent normals of variance \(s_j\) and put
\(Z=\sum Z_j\). Give \(Z_j\) weight \(j+1\), omitting zero variables.
A product of Hermite polynomials in the standardized variables has
weight the sum of their degrees times the corresponding weights.

For \(j\ge1\) the projection of \(\sign Z\) onto weight \(j-1\) has
squared norm \(q_{j+1}\). Indeed correlate the standardized variables
on two copies by \(t^{j+1}\) separately for each \(j\).
The terminal correlation is \(P(t)\), so the expected sign product
is \(K(P(t))\). The coefficient of \(t^{j-1}\) is the asserted norm.
Multiply the projection by \(\sqrt{s_j/q_{j+1}}\), using zero when the
denominator vanishes. The resulting polynomial \(h_j\) uses only
\(Z_l\) with \(l\le j-2\) and satisfies
\begin{equation}\label{eq:pairing}
 \E h_j^2\le s_j,\qquad
       \E[h_j\sign Z]=\sqrt{p_{j+1}q_{j+1}} .
\end{equation}
In particular \(h_1=0\). We construct an output vector with one piece
of order \(j\) for each \(s_j\). Its effect on a typical row has two
parts, a fresh Gaussian projection of weight \(j+1\) and a small
shift \(u h_j\) of weight \(j-1\).

\subsection{Two Gaussian identities}

Use \(d_0\sim d\) working columns of \(X\), with a few other columns
specified shortly. For a feature vector \(Y\) and a row vector \(A\)
in the sense of a vector indexed by observations, define
\[
  (TY)_i=d_0^{-1/2}\sum_{a\ {\rm working}}\partial_{ia}Y_a,\qquad
  (T^*A)_a=d_0^{-1/2}\sum_i X_{ia}\diamond A_i
\]
on working coordinates, extending the second operator by zero.
These operators are adjoint in Gaussian \(L^2\) by the Hermite
recurrence. The polynomials can depend on all inputs, including
columns outside the working block.

On row vectors of order \(j-1\), and for row vectors \(A,B_0\)
of any fixed bounded orders and bounded \(L^2\) norms, respectively,
\begin{align}
 \|TT^*-I\|_{\op}&\le (j-1)/d_0,\label{eq:TT}\\
 \langle T^*A,T^*B_0\rangle
       &=\langle A,B_0\rangle+O_{L^2}(d_0^{-1/2}).\label{eq:adj}
\end{align}
For~\eqref{eq:TT} differentiate. Besides \(A_i\) one gets
\(d_0^{-1}\sum_{l,a}X_{la}\diamond\partial_{ia}A_l\).
For each of the \(j-1\) input slots, restrict to working coordinates,
interchange its row index with the output row index, keep its feature
index and symmetrize. Each map has norm at most one. In particular
\(T^*\) and hence \(T\) are bounded at each fixed order.

For~\eqref{eq:adj} mark the two newly inserted Gaussian slots.
In the Wick product rule for the ordinary pairing of the two outputs,
terms pairing the two marks with each other give exactly the ordinary
pairing \(\langle A,B_0\rangle\). In every other term, contract
the specified pairs of old slots across the two kernels. If both
marks are free, the common feature index repeated on them gives
a factor \(\sqrt{d_0}\) in Frobenius norm before division by \(d_0\).
If one is paired to an old slot, the corresponding output row is
contracted against that slot's row, and its feature stays free on the
other mark. If both are paired to old slots, the two output rows
contract against opposite slots and those slots' features contract
with each other. In both latter cases all contractions are across
the two old kernels with norm at most the product of their Frobenius
norms. There are boundedly many terms and factorial factors.
Symmetrization cannot increase the norm. This proves~\eqref{eq:adj}.
Also, for a deterministic unit vector \(y\),
\(\|\langle y,T^*A\rangle\|_{L^2}=O(d_0^{-1/2})\) by inserting \(y\)
on the new feature index before symmetrization.

\subsection{Removing a row}

Set aside one supply column. All feature vectors vanish there.
Delete row \(i\) outside the supply column by conditional expectation
given the remaining variables, indicated by \({}^{(-i)}\).
For any fixed-degree feature vector \(Y\) of bounded second moment,
\begin{equation}\label{eq:delete}
                 \sum_i \E\|Y-Y^{(-i)}\|^2\le
                    (\deg Y)\E\|Y\|^2 .
\end{equation}
Each Hermite monomial is lost at most once per distinct nonsupply row
it uses. Let \(W_i=X_i^\top Y^{(-i)}\), and use row norm
\(\|A\|_n=\|A\|/\sqrt n\). If the coordinates of \(Y\) outside the
working block depend only on the supply, then
\begin{equation}\label{eq:row}
      XY=W+\sqrt{d_0}\,TY+E_0,\qquad \E\|E_0\|_n^2=O(1/n).
\end{equation}
Indeed ordinary multiplication adds the derivative to the Wick product.
The omitted part of the latter on row \(i\) is bounded in \(L^2\) by
\(C_J\|Y-Y^{(-i)}\|_{L^2}\) by insertion and symmetrization. This gives
the error in~\eqref{eq:row}.

If finitely many such coefficients have a joint Gram converging in
probability to a constant, the empirical law of the associated \(W_i\)'s
converges in probability to the centered normal with that covariance,
including all fixed moments. For a uniform row the omitted coefficients
still have this Gram by~\eqref{eq:delete}. Conditional on them the
row is fresh. For two uniform distinct rows omit both from both
coefficients, changing the evaluations by \(o_{L^2}(1)\) by the same
estimate and independence of each evaluated row. Conditional independence
then gives convergence of empirical averages by second moments. All
fixed moments are bounded by the polynomial norm bounds. On two inputs
of correlation \(t\) one deletes the two versions of a row together.
The limiting cross covariance for the evaluations is then \(t\) times
the limiting cross Gram of the coefficients.

We will also use the following observation. If a homogeneous polynomial
vector \(Y\) of fixed degree and bounded second moment has squared norm
converging in probability to a constant, its derivative has operator
norm tending to zero in every fixed \(L^p\). Indeed the squared norm
converges also in \(L^2\). Every positive-order derivative tensor of
that squared norm has vanishing \(L^2\) Frobenius norm by the chaos
isometry and bounded degree. Taylor expansion on a ball of any fixed
radius \(R\) about the random input bounds the norm of \(Y\) there
with high probability by a constant independent of \(R\).
Interpolation on a diameter at a fixed number of equally spaced points
bounds the derivative of each scalar projection at the center by
\(C_J/R\) times this bound. Send \(R\to\infty\) and use the bounded
moments of the full derivative tensor for uniform integrability.
For two such vectors on correlated inputs the inner product therefore
concentrates by the Gaussian Poincar\'e inequality and the product rule.
Its expectation is zero for unequal orders and carries the factor
\(t^j\) at common order \(j\).

\subsection{Induction on the order}

Reserve disjoint blocks of \(\lfloor\sqrt d\rfloor\) columns for the
positive orders. The rest except the supply column are working columns.
Take \(Y_0\) deterministic with squared norm \(s_0\) there.
Inductively make \(Y_j\) of order \(j\) with
\[
           \langle Y_j,Y_l\rangle\ \longrightarrow\
                     \1_{\{j=l\}}s_j\qquad\text{in probability}.
\]
For each earlier order form \(W_{il}=X_i^\top Y_l^{(-i)}\).
Evaluate \(h_j\) rowwise on these arguments to get \(A_j\).
On one input the empirical moments have the desired limits.
On two copies the observation above gives cross Gram \(t^l s_l\)
at equal orders, and hence correlation \(t^{l+1}\) in each nonzero
row variable of that order. Thus for fixed \(0<t<1\)
\[
       \E\|A_j\|_n^2\longrightarrow\E h_j^2,\qquad
       n^{-1}\E\langle A_j(X),A_j(X')\rangle
                     \longrightarrow t^{j-1}\E h_j^2 .
\]
Write the latter normalized expectation as \(E(t)=\sum_m e_m t^m\)
where \(e_m\) are the nonnegative mean squared row norms in each chaos.
At fixed \(0<t<1\) and \(r=j-1\) the two limits give
\[
 \sum_m e_m(t^m-t^r)^2=E(t^2)-2t^r E(t)+t^{2r}E(1)\to0.
\]
For \(m\ne r\) the absolute difference is at least \(t^r(1-t)\).
Thus projection \(\widehat A_j\) on order \(j-1\) differs from \(A_j\)
by \(o(1)\) in mean squared row norm.
The normalized pairings with earlier arrays tend to zero by the
one-input empirical law and orthogonality of the different weights.

Take the working part of \(Y_j\) to be \(T^*(\widehat A_j/\sqrt n)\).
On its own reserve put independent normalized order-\(j\) univariate
Hermite polynomials in distinct supply entries, scaled so their total
expected squared norm is \(s_j-\E h_j^2\). Use disjoint entries across
reserves, possible since \(J\sqrt d=o(n)\). The reserve squared norm
concentrates by the law of large numbers. All other coordinates are zero.
Now~\eqref{eq:adj} and the deterministic-vector bound give the claimed
Grams, and~\eqref{eq:TT} gives
\(\|\sqrt n\,TY_j-A_j\|_n\to0\) in probability. This proves the induction.

\subsection{The small gain after normalization}

Let \(Y=\sum Y_j\), \(W_i=\sum_l W_{il}\) and \(A=\sum_{j\ge1} A_j\).
From~\eqref{eq:row}, \(XY=W+uA+o_p(u)\) in row norm.
The empirical joint law of \(W,A\) tends to that of \(Z,\sum h_j\)
with bounded second moments in probability. A change of sign on adding
\(uA\) occurs on a vanishing fraction of rows, by first removing a fixed
strip about zero and then shrinking the strip. Thus the linearization
error divided by \(u\) vanishes by Cauchy--Schwarz, and the first-order
term tends to \(\sum_j\E[h_j\sign Z]\).

The necessary centering at this scale uses the actual norm of \(Y\).
We have
\[
              \frac1{nu}\sum_i(|W_i|-\mu\|Y\|)=o_p(1).
\]
Indeed replacing \(Y\) in the mean by \(Y^{(-i)}\) costs \(O(d^{-1/2})\)
in \(L^1\) by~\eqref{eq:delete}. The resulting summand \(e_i\)
is centered over its own nonsupply row. For \(i\ne l\) let \(e_i'\)
also delete \(l\) from the coefficients, and define \(e_l'\)
symmetrically. Conditional centering gives
\(\E e_i e_l=\E(e_i-e_i')(e_l-e_l')\).
Averaged over ordered pairs, \(\E|e_i-e_i'|^2=O(1/n)\)
by~\eqref{eq:delete}, since the evaluated row is independent of both
coefficient choices. The diagonal second moments are bounded. Hence
the normalized sum of the \(e_i\)'s has variance \(O(1/d)\).

Now \(\|Y\|\to1\) in probability. Dividing the centered gain by this
norm gives exactly \(H_X(Y/\|Y\|)\), using any unit vector at degeneracy.
By~\eqref{eq:pairing} we get \(\sum_m\sqrt{p_m q_m}\). Two copies
have limiting overlap \(\sum_j s_j\rho^j\). The single polynomial
\(\sum_{j\le m_0}Y_j\) gives squared projection tending to \(T_{m_0}(p)\)
by Gram convergence when the latter is positive. Otherwise use zero.
This proves the finite-profile construction.
\section{The cost of a profile}\label{sec:loss}

An exact identity will account both for mass missing from a profile
and for the scale in Theorem~\ref{th:sharp}. Let \(G\) now denote a
standard Gumbel variable with distribution function
\(g(t)=\exp(-e^{-t})\), mean \(\gamma\) and variance \(\sigma^2=\pi^2/6\).
The variance also follows from the calculation in the next section.
Write \(g_m(t)=g(t-\log m)=g(t)^m\) and
\[
         F(t)=P(g(t))=\sum_m p_m g_m(t),\qquad
         J(t)=g(t)^2K(F(t))=\sum_m q_m g_m(t).
\]
Thus \(F\) smooths the masses on the logarithmic index scale.
For \(a>0\) the following two nonnegative costs add to twice the loss,
with \(w=1/h\).
\begin{align}
 2(V-\cV(p))={}&
  \sum_m\int_\R
   \frac{(\sqrt{p_m}\,h(F)-\sqrt{q_m})^2}{h(F)}
                       \dd g_m \nonumber\\
 &+\int_\R (J-K(F))\dd w(F).\label{eq:loss}
\end{align}
Indeed \(\int h(F)\dd F=\int w(F)\dd K(F)=\int_0^a h\).
Expand the squares and integrate by parts, using
\(J-K(F)\to0\) at either end and bounded \(w\).
The last term is nonnegative because \(J\le K(F)\) and \(w\) decreases.
For \(a=0\) all terms vanish. Thus \(\cV(p)\le V\).

\subsection{Hiding a prescribed amount of mass}

Every subprobability can be approximated by finite probability
profiles with convergence of the value, overlap and projection.
First truncate to finite support. The coefficients \(q_m\) increase
to the original ones and their sums converge by continuity of \(K\).
For \(a<1\), put the missing mass on the integers with
\(L\le\log m\le2L\), proportionally to \(1/m\).
Denote the resulting masses and coefficients by \(p_m^L,q_m^L\).
For \(\log m/L\to1+s\) with \(0<s<1\),
\begin{equation}\label{eq:hide}
             \liminf_{L\to\infty} q_m^L/p_m^L
                         \ \ge\ K'(a+(1-a)s).
\end{equation}
Indeed write \(K(z)=\sum_{k\ge1} c_k z^k\).
In the convolution for a fixed \(k\) choose one index to be
\(m-2\) minus the sum of the other \(k-1\) indices. Restrict the latter
to at most \(m/L\) each. The chosen index lies in the added part and
has mass at least \(p_m^L\). The \(k\) choices are disjoint for large
\(L\). The mass through \(m/L\) tends to \(a+(1-a)s\) by the harmonic
sum estimate. First sum over finitely many \(k\), then increase the
cutoff to obtain~\eqref{eq:hide}. The estimates for finitely many terms
are uniform on compact subintervals. Riemann sums on the log scale
and exhaustion show that the added part earns at least
\(\int_a^1 h\) in the limit inferior.

Conversely the loss in~\eqref{eq:loss} has limit inferior at least the
original loss. On compact \(t\)-intervals \(F^L,J^L\) and their first
derivatives converge uniformly, since the power series have bounded
total masses and \(g(t)\) stays below one. Keep finitely many terms
and a compact interval, then exhaust by nonnegativity.
This proves convergence of the values. At fixed \(\rho<1\) and fixed
\(m_0\) the added terms vanish from both statistics. A diagonal choice
in Section~\ref{sec:build} proves attainment in
Theorems~\ref{th:pair} and~\ref{th:predict}. The zero profile now gives
the lower bound \(V\) on the optimum. For the upper bound choose a
measurable near-maximizer, for instance on an increasingly fine net,
and use confinement and~\eqref{eq:loss}.\fin

\section{How much mass can remain visible?}\label{sec:lower}

We prove the overlap and projection bounds. The first term of~\eqref{eq:loss}
charges for predicting \(h(F(\log m+G))\) given \(m\), with predictor
\(\sqrt{q_m/p_m}\) where \(p_m>0\). Even the best predictor incurs
a cost because \(G\) is unseen.

\begin{lemma}\label{le:kernel}
Let \(\nu\) be a finite positive measure supported on an interval of
length \(A\), and \(F_\nu(t)=\int g(t-s)\nu(\dd s)\). Uniformly in
such measures, as \(A\to\infty\),
\[
 \int\E[(G-\gamma)F_\nu(s+G)]\nu(\dd s)
 \ \ge\ \frac{\sigma^2-o(1)}{A}\,\nu(\R)^2 .
\]
\end{lemma}
\begin{proof}
For an independent copy \(G'\), \(G-G'\) has logistic density
\(l(v)=e^v/(1+e^v)^2\), by taking a ratio of independent exponential
variables. Symmetrizing over \(s,s'\) and \(G,G'\) makes the left side
the pair integral of
\[
     J_0(s-s')=\tfrac12\int_{|s-s'|}^\infty v l(v)\dd v .
\]
Indeed the two contributions at opposite shifts average to half the
expectation of \(G-G'\) over \(G-G'\ge s'-s\).
This kernel has integral \(\E(G-G')^2/2=\sigma^2\).
The Fourier transform of \(l\) at frequency \(t\) in radian units is
\(\phi(t)=\pi t/\sinh(\pi t)\) by the beta integral after substituting
\(e^v\) and the gamma reflection formula. Expansion at zero gives
\(\sigma^2=\pi^2/6\). Since \(J_0'(v)=-v l(v)/2\),
its transform is \(-\phi'(t)/(2t)\ge0\), with continuous extension
at zero. Fourier inversion therefore gives a positive semidefinite
pairing on finite measures.
Use Cauchy--Schwarz against Lebesgue measure on the interval enlarged
by \(\sqrt A\) at both ends. Its pairing with each unit point mass
on the original interval is at least \(\sigma^2-o(1)\).
Its self pairing is at most \((A+2\sqrt A)\sigma^2\).
\end{proof}

\subsection{A lower bound on the loss}

Consider profiles with \(V-\cV(p)=O(L^{-2})\), allowing the profile to
depend on \(L\). Let \(\nu_0=\sum p_m\delta_{\log m}\).
If \(\liminf F(L+\sqrt L)\ge r>0\), we claim
\begin{equation}\label{eq:lower}
            \liminf 2L^2(V-\cV(p))\ge \sigma^2 B(r)^3 .
\end{equation}

First, every interval of length one has \(\nu_0\)-mass \(O(L^{-2/5})\).
For \(z>0,y\ge0\), \((z-y)^2/z\ge(\sqrt z-\sqrt y)^2\).
Thus the first cost in~\eqref{eq:loss} at \(m\), divided by \(p_m>0\),
dominates the variance of \(\sqrt{h(F(\log m+G))}\).
On an interval of mass \(v\) containing \(\log m\), the events
\(G\le-2\) and \(G\ge2\) separate the values of \(F\) by at least
\((g(1)-g(-1))v\). Since \((\sqrt h)'(x)\ge C x\) on \((0,1)\)
for a positive constant \(C\), the variance is at least a constant
times \(v^4\). Summing over the interval proves the bound.

Partition a compact subinterval of \((0,r)\). For each piece
\(I=[u_0,v_0]\), take its preimage \([t_u,t_v]\) under \(F\).
The preimages lie between a fixed lower bound and \(L+\sqrt L\)
eventually, since \(F\le g\). Let \(\nu\) be the restriction of
\(\nu_0\) to this preimage trimmed by \(5\log L\) at both ends.
Its mass is \(v_0-u_0+o(1)\). Indeed the mass within \(5\log L\)
of either endpoint is negligible by the unit-interval estimate,
and a larger Gumbel displacement has probability \(O(L^{-5})\).
In particular \(A=t_v-t_u\to\infty\).

Clamp \(h(F)\) and the predictor to \([h(u_0),h(v_0)]\), calling
the first result \(H\). Clamping decreases \((z-y)^2/z\)
by monotonicity in each argument away from equality. Then
\begin{align*}
 \int \E[(G-\gamma) H(s+G)]\nu(\dd s)
 &\ge \min_I h'\int \E[(G-\gamma) F_\nu(s+G)]\nu(\dd s)\\
 &\quad -o(L^{-1}).
\end{align*}
Indeed take half the expected product of the differences on two
independent Gumbel draws. With both absolute values at most \(5\log L\),
the increments of \(H\) dominate the corresponding increments of
\(F_\nu\) times \(\min_I h'\), since the remaining measure is positive.
The discarded first moments are \(O(L^{-5}\log L)\).
Subtracting the clamped predictor from \(H\) leaves this covariance
unchanged. By Cauchy--Schwarz and Lemma~\ref{le:kernel}, the contribution
of this restriction to twice the loss is at least
\[
   (1-o(1))\,\frac{\sigma^2}{A^2}
           \frac{(\min_I h')^2}{h(v_0)}(v_0-u_0)^3 .
\]
Here the squared norm of the centered Gumbel in the pairing is
\(\sigma^2\nu(\R)\), and \(A=O(L)\) makes the error negligible.

The restrictions are disjoint. For \(b_I=((\min_I h')^2/h(v_0))^{1/3}\),
H\"older gives
\[
 \sum_I\frac{(b_I |I|)^3}{A_I^2}
       \ge\frac{(\sum_I b_I |I|)^3}{(\sum_I A_I)^2}.
\]
The total length is at most \(L+o(L)\). Take the limit at fixed
partition, refine, then exhaust \((0,r)\). This proves~\eqref{eq:lower}.

At \(L=c/\sqrt\eps\) we have \(F(L)=\rho_\eps S(\rho_\eps)\), and
\(F(L+\sqrt L)\ge g(\sqrt L-\log(1+e^{-L}))T_{m_\eps}(p)\).
Hence if either statistic has lower limit \(r>0\) under loss at most
\(\eps+o(\eps)\), then \(2c^2\ge\sigma^2 B(r)^3\), or \(r\le r(c)\).
For the closed regions approximate each point to \(o(\eps)\) separately.
Consequently for each sufficiently small fixed \(\eps\) the forbidden
targets with a fixed positive excess in either coordinate are separated by
positive distance from the region. Otherwise a sequence of such
approximations would contradict the bound. This proves the upper
assertions of Theorem~\ref{th:sharp}.
\section{Attaining the transition}\label{sec:match}

For the reverse inequality it suffices to put any fixed amount
\(0<a<r(c)\) of mass below the degree cutoff. The unused mass is
valuable here. It keeps \(h\) and all its derivatives bounded on
the interval we will use.

Fix \(\delta>0\) and let \(\lambda\) be the probability density on
\((0,a)\) proportional to
\[
                   b(x)+\delta[x(a-x)]^{-11/12}.
\]
Let \(R\) be its inverse distribution function on \([0,1]\), extended
constantly outside. Put \(f=R'\). For \(0<s<1\) and \(e=\min(s,1-s)\)
we have \(f(s)\asymp e^{11}\) and \(|f'(s)|\le C e^{10}\).
Indeed the distribution at the lower endpoint is comparable with
\(x^{1/12}\), and the upper tail behaves symmetrically. Differentiate
\(R'=1/\lambda(R)\) for the derivative bound. Constants may depend on
\(a,\delta\).

Take \(s_m=(\log m)/L\) and
\[
             p_m=\frac{f(s_m)}{c_L Lm},\qquad \sum_m p_m=a.
\]
Then \(c_L=1+O(L^{-12})\) and
\begin{equation}\label{eq:riemann}
                \sum_{s_m\le s}p_m=R(s)+O(L^{-12})
                        \quad\text{uniformly in }s.
\end{equation}
Indeed the error comparing the unnormalized sum with the integral
is at most twice the total variation of \(f((\log x)/L)/(Lx)\)
on \(x\ge1\), bounded by
\(2\int_0^1 e^{-Ls}|f'(s)/L-f(s)|\dd s\).
Thus \(T_{m_\eps}=a\), and \(S(\rho_\eps)\to a\) by first restricting
to \(s_m\le1-\zeta\), then letting \(\zeta\downarrow0\).

\subsection{Identifying the predictor to first order}

Put \(r_L=L^{-1/4}\). On the middle range
\(r_L\le s_m\le1-r_L\) we claim, uniformly,
\begin{equation}\label{eq:ratio}
              q_m/p_m=K'(R(s_m))+o(L^{-1}).
\end{equation}
A crude estimate of the largest summand in a convolution would lose
precision at this step. Instead weight each summand by its fraction
of the total index \(m-2\). By symmetry this gives exactly
\[
 \frac{q_m}{p_m}=\frac{m}{m-2}\sum_{k\ge1} k c_k
   \sum_{i_1,\ldots,i_{k-1}\le m}
         p_{i_1}\cdots p_{i_{k-1}}\,W(m-2-i_1-\cdots-i_{k-1}),
\]
where \(W(j)=f(s_j)/f(s_m)\) for \(j>0\) and zero otherwise.
The inner indices start at one. Replacing \(W\) by one gives, apart
from the prefactor, \(K'(\sum_{i\le m}p_i)\).

Here \(0\le W\le C L^{11/4}\). Both sums beyond \(k>C_0\log L\)
are \(O(L^{-5})\) for large enough \(C_0\), by \(a<1\).
In the remaining terms call an index large if it exceeds \(mL^{-12}\).
Use the product masses in the inner sum, whose total is at most one.
Write \(j=m-2-\sum i_\ell\).
\begin{itemize}
\item With no large index, \(W=1+O(L^{-10})\) by
\(|(\log f)'|\le C/e\) and \(m\ge\exp(L^{3/4})\).
The mass with any large index is \(O(k\log L/L)\) by the harmonic
sum bound. When \(j\ge mL^{-8}\), the same derivative estimate
gives \(|W-1|\le C\log L/(Lr_L)\).
\item For \(j\le0\) either two indices are large, of mass
\(O(k^2\log^2 L/L^2)\), or one is within \(2mL^{-8}\) of \(m\),
of mass \(O(k L^{-9})\).
\item For \(0<j<mL^{-8}\) some index is at least \(m/(2k)\).
With the other indices fixed it lies in an interval of length at most
\(2mL^{-8}\), with point masses bounded by \(Ck/(Lm)\).
The total mass \(O(k^2 L^{-9})\) absorbs even the worst bound on \(W\).
\end{itemize}
The summed errors are \(o(L^{-1})\), even allowing the logarithmic
factors from summing \(k c_k\). Now \(m/(m-2)=1+o(L^{-1})\).
Use~\eqref{eq:riemann} and bounded \(K''\) on \([0,a]\)
to prove~\eqref{eq:ratio}.

Off the middle range the total \(p\)- and \(q\)-masses are
\(O(L^{-3})\). For \(p\) this follows even with \(2r_L\)
in place of \(r_L\), by~\eqref{eq:riemann}. In a retained
convolution of order at most \(C_0\log L\), if all indices lie in
that narrower range, two plus their sum lies in the middle range.
Use a union bound with \(\sum k c_k a^{k-1}=K'(a)\) and the same
geometric tail as before. Thus the omitted part of the first cost
in~\eqref{eq:loss} is \(O(L^{-3})\), since \(h,1/h\) are bounded here.

\subsection{Evaluating the cost}

By~\eqref{eq:riemann}, \(F(t)=\E R((t-G)/L)+O(L^{-12})\).
Consequently, uniformly in \(m,y\),
\[
 h(F(\log m+y))=h(R(s_m))+
       h'(R(s_m))f(s_m)(y-\gamma)/L+O((1+y^2)/L^2).
\]
This is Taylor's formula with bounded second derivatives.
The second cost of~\eqref{eq:loss} is \(o(L^{-2})\).
Below \(t=L^{3/4}/2\) one has \(F(t)=O(L^{-3})\) by the endpoint
bound and the Gumbel tail. Above this point \(1-g^2\) is exponentially
small in \(L^{3/4}\). Use bounded variation of \(w\) on \([0,a]\).

In the first cost divide each middle term by \(p_m\).
Equation~\eqref{eq:ratio} gives
\(\sqrt{q_m/p_m}=h(R(s_m))+o(L^{-1})\), since \(h\ge\mu\).
Square the difference with the expansion above at \(y=G\), divide
by \(h(F)\) and average. After multiplication by \(L^2\) this gives
\(\sigma^2 h'(R(s_m))^2 f(s_m)^2/h(R(s_m))+o(1)\) uniformly,
by the Lipschitz bound on \(w\) and finite Gumbel moments.
Summing with~\eqref{eq:riemann} yields
\[
 \lim 2L^2(V-\cV(p))
  =\sigma^2\int_0^1 \frac{h'(R)^2}{h(R)} f^3\dd s
  =\sigma^2\int_0^a \frac{b(x)^3}{\lambda(x)^2}\dd x .
\]
As \(\delta\downarrow0\) this tends to \(\sigma^2 B(a)^3\)
by dominated convergence, since the unnormalized density dominates
\(b\). This is strictly below \(2c^2\). Choose \(\delta\) first and
then \(L\) large. The gain now has strict slack above \(V-\eps\).
Attainment for each fixed \(\eps\), followed by taking \(a\) arbitrarily
close to \(r(c)\), completes Theorem~\ref{th:sharp}.\fin
\section{Allowing both sites to move}\label{sec:sites}

We finish the transfer to arbitrary sites. For one sample write arbitrary sites
as \(w+tv\pm sv\), where \(w\perp v\), \(\|v\|=1\), \(s\ge0\).
Let \(g_i=X_i^\top v\), let bars denote sample means, and write
\(A_n(v,t)=\overline{|g-t|}\). Completing squares gives the saving
before centering and scaling in~\eqref{eq:score} as
\[
 2w^\top\bar X-\|w\|^2+2t\bar g-t^2
                     +A_n(v,t)^2-(s-A_n(v,t))^2.
\]
The first two terms together are bounded above by
\(\|\bar X\|^2=O_p(\eta^2)\).

In the population write \(a(t)=\E|G-t|\) for a standard normal \(G\).
The even function \(a(t)^2-t^2\) has its unique maximum \(\mu^2\)
at zero. For \(t>0\) its derivative is
\(-2\cov(|t-G|,\sign(t-G))<0\), since the conditional mean of the
sign at absolute value \(z\) is the strictly increasing
\(\tanh(tz)\). This also proves the population optimality used in
Section~\ref{sec:question}.

Fix a constant \(C>0\) and consider all fits with \(S_X\ge-C\).
We first rule out unbounded thresholds. By sign choice take \(t>0\).
With \(B_n=\overline{(g-t)_+}\) we have
\[
  A_n=t-\bar g+2B_n,\qquad
  2t\bar g-t^2+A_n^2=\bar g^2+4(t-\bar g)B_n+4B_n^2 .
\]
For \(t\ge T>1\), \(tB_n\le\overline{g^2\1_{\{|g|>T\}}}\), which
tends uniformly to zero in probability as dimension and then \(T\)
increase. Indeed the tail is bounded by twice
\(\big(\overline{g^2}-\overline{\min(g^2,T^2/2)}\big)\).
The first mean tends uniformly to one by a
fixed sphere net and Gaussian square concentration. The second tends
uniformly to its expectation at fixed \(T\) by the increment estimate
in Section~\ref{sec:upper}, using the fixed Lipschitz constant of the
truncated square. Also \(|\bar g|\le\|\bar X\|\).

On bounded \(t\)-intervals the centered process
\((A_n(v,t)-a(t))/\eta\) has bounded expected absolute supremum and
the same vanishing modulus as before. Include \(t\) as one more net
coordinate, since the absolute increment is bounded by a Gaussian
absolute projection plus the change of threshold. The population
separation therefore forces \(t=o_p(1)\) uniformly over the fits
under consideration. Coincident sites cannot qualify since their
saving is at most \(\|\bar X\|^2\).
Using the modulus at zero, \(a(t)\to\mu\), and
\(a(t)^2-t^2\le\mu^2\) in the square completion proves
\[
                 S_X\le H_X(v)+o_p(1)
\]
uniformly there. Their partitions disagree with the centered split
on at most \(o_p(1)\) of the fresh Gaussian mass.

Apply these estimates to each sample. The unrestricted one-sample
upper bound is now \(V+o_p(1)\), by separating negative scores from
the competitive ones. Thus for any pair with nonnegative average both
scores are bounded below by a fixed negative constant with probability
tending to one. Agreement at least \(A(r)\) then forces angle at most
\(\arccos(r)+o_p(1)\) after orientation. The upper bound of
Section~\ref{sec:upper} applies. The smaller score is bounded by the
average and the construction already uses admissible sites.\fin

For separate access replace each competitive pair by the centered
split in the direction of its own site difference, choosing a fixed
direction on degeneracy. This is an allowed procedure. At any fixed
lower gain targets the two directions lose at most a vanishing
amount of gain and agreement, by the same argument. This proves the
transfer also for the separate values, with no claim about changing
the sites available from a fixed query transcript.
\section{The price of a small perturbation}\label{sec:small}

We now prove Theorem~\ref{th:price}. The first-order coefficient has
an integral form that explains its monotonicity.
Take $\rho=1-\delta$ and use
\[
       b(x)=L'(x)/L(x)=x/(1-x^2),\qquad
       a(x)=
       \begin{cases}
           1 &\text{for shared rows},\\
           2+xb(x)&\text{for correlated entries}.
       \end{cases}
\]
For $0\le x\le r<1$ put $t_r(x)=D(r)/D(x)$.
For fixed \(0<r<1\) the coefficient in~\eqref{eq:constant} is
\[
 C(r)=\tfrac14\int_0^r D(x)a(x)\left(1-\frac1{t_r(x)}\right)\dd x .
\]
Indeed \(D(2+xb)=2(xD)'\) and \(L(2+xb)=(xL)'+L\).
The integral increases strictly with \(r\) and the endpoint limits
follow from~\eqref{eq:constant}.

At \(r=1\) the only curve is \(y=x\), with cost
\[
 \int_0^1 D(x)\left(1-\sqrt{(1+M(x)/L(x))/2}\right)\dd x.
\]
This gives the stated shared-row answer. In the entry model set
\(x=1-\delta s\) and extend the transformed integrand by zero for
\(s>1/\delta\). The ratio
\[
      M(x)/L(x)=(1-\delta)^2\sqrt{(1-x^2)/(1-(1-\delta)^2 x^2)}
\]
tends to \(\sqrt{s/(s+1)}\). Its deficit from one for \(s\ge1\) is
at most \(2\delta+\delta x^2/(1-x^2)\le3/s\) on the active interval.
After scaling by \(\delta^{-3/4}\) the integrand is thus dominated by
\(C s^{-1/4}\min(1,1/s)\), proving~\eqref{eq:perfect}.
\lead{How far the two paths can separate.}
For an optimizer in~\eqref{eq:cost} put
\[
 z=x-y,\qquad u=y',\quad p=z'=1-u,\qquad
 c=1-M(y)/L(x).
\]
Here $0\le p,u,c\le1$. The loss integrand equals
\begin{equation}\label{eq:pairloss}
 \frac{D(x)}4\{(\sqrt{p+cu}-\sqrt p)^2+
                      (\sqrt{2-p-cu}-\sqrt{2-p})^2\}.
\end{equation}
The trial $y=\min(x,r)$ costs $O_r(\delta)$. On every $[0,R]$ with $0<R<r$, $z$ tends uniformly to zero. By compactness pass to any uniform subsequential limit. The derivatives converge weakly in $L^2$ to the limiting derivative. On every $[0,a]$ with $0<a<1$, including $a>r$, the integrands converge uniformly in velocity along these curves. The limiting integral there is weakly lower semicontinuous by convexity in the velocity and strong continuity on bounded velocities. Hence the limiting curve has zero loss at $\delta=0$ on every such prefix. Wherever $z>0$ that forces $y'=0$ almost everywhere. Since $z$ is nondecreasing and $y(1)=r$, the limit is $\min(x,r)$.

In fact $z(R)=O_R(\delta)$, allowing dependence on $r$. Take $R<R'<r$. On $[R,R']$, $c\ge c_0 z$ with $c_0>0$ by the curvature formula. For $R\le v<w\le R'$ the first square in~\eqref{eq:pairloss} gives
\[
 z(v)(w-v-(z(w)-z(v)))\le C\int_v^w cu\,\dd x
                   \le C\{\delta+\sqrt{\delta(z(w)-z(v))}\}.
\]
Indeed $cu$ equals the square of the difference plus twice $\sqrt p$ times the difference. Starting from $z(R)>\delta$, cut at each doubling of $z$ or the final endpoint. Each interval has length at most $z(v)+C\sqrt{\delta/z(v)}$. Summing gives
$R'-R\le 2 z(R')+C'\sqrt{\delta/z(R)}$, proving the assertion.

\lead{A scalar lower bound attaining the correct coefficient.}
On $[0,R]$ put $\lambda=1-1/t_R$, $f=D\lambda/4$ and $A=D\lambda^2/(4(1-\lambda))$. Equivalently $A=(D(R)-D(x))^2/(4D(R))$. Direct differentiation gives
\[
                   A'=-fb,\qquad A(R)=0 .
\]
For any $0\le\lambda<1$, the first square times $D/4$ dominates
$f c u-Ap$ by the arithmetic-geometric mean inequality. Now
\[
           c=\delta a+bz+O_R(\delta^2),\qquad
              \int_0^R p\,\dd x=O_R(\delta).
\]
Integrating and using $z(0)=0$ gives a lower bound
$\delta C(R)+\int_0^R(fbz-Az')\dd x-O_R(\delta^2)
 =\delta C(R)-O_R(\delta^2)$.
Send $R$ up to $r$ after the small-noise limit.

For the matching construction fix $R<r$. Take $z=\delta v$ on $[0,r]$ with $v(0)=0$ and solve
\[
                v'=\frac{a+bv}{t_r^2-1}\qquad (x\le R).
\]
For any fixed piecewise smooth such choice with bounded nonnegative derivative, the limiting loss divided by $\delta$ on $[0,r]$ is
\[
           \int_0^r \frac D4(\sqrt{v'+a+bv}-\sqrt{v'})^2\dd x .
\]
The chosen derivative gives equality in the arithmetic-geometric mean bound with $\lambda=1-1/t_r$ on $[0,R]$. Thus the cost there is at most $C(r)$ by integration by parts, since the terminal term is $-A(R)v(R)$ with $A$ now defined using $t_r$.

In fact $v(x)=(\int_0^x L(s)a(s)\dd s)/(L(r)-L(x))$, by differentiation after multiplication by the denominator. Hence $v(R)=O_r((r-R)^{-1})$. On $[R,r]$ use constant slope $(1+v(R))/(r-R)$. Rationalizing the square bounds the remaining limiting cost by $C_r(1+v(R))(r-R)^2$, tending to zero. Finally keep $z$ constant until $x=r+\delta v(r)$ and then take $y=r$. This last extension costs $O_{r,R}(\delta^2)$, and all slope constraints hold for small $\delta$ at fixed $R$. This gives~\eqref{eq:constant}.
\subsection{Uniform bounds} We prove~\eqref{eq:uniform}. Keep $p,u,c,z$ from~\eqref{eq:pairloss}. The loss per unit $x$ is comparable to $D(x)c^2u^2/(p+cu)$ by rationalizing both squares. Also $c\gtrsim\delta+xz$ in both models by $L(y)/L(x)=\sqrt{(1-x^2)/(1-y^2)}$. For $r\le\sqrt\delta$, $c\gtrsim\delta+x^2$ since $z\ge x/2$ above $2r$. Cauchy--Schwarz with $\int u=r$ and $\int_0^1(\delta+x^2)^{-2}\dd x\lesssim\delta^{-3/2}$ gives the required lower bound, since $1-r+\delta$ is then bounded away from zero.

On any interval where $y$ increases by $h$, Cauchy--Schwarz also gives
\[
     h^2\lesssim\loss_\rho(r)
          \int\frac1D\left(\frac{p}{c^2}+\frac u c\right)\dd x .
\]
On the part from $y=r/2$ to $r$, use $c\gtrsim\delta+r z$ and $p=z'$ to bound this integral by $C/(r\delta)$. This gives the $\delta r^3$ bound. For correlated entries with $w=1-r+\delta<1/8$ take instead the part from $y=1-3w$ to $1-2w$. Here $D\gtrsim w^{-1/4}$ and $c\gtrsim (\delta+z)/w$ by the exact ratio and $z\le1-r$. The integral is at most $C w^{1/4} w^2/\delta$. This proves the remaining lower bound.

For the upper bound when $r\ge1/4$, take $y=\min(x,r)$. In the first case $c=\delta$ on the increasing part. In the second $c\lesssim \min(1,\delta/(1-x))$ there, giving the stated bound by integration. For $r<1/4$ and $r\le\sqrt\delta$ take constant slope $r/\min(2\sqrt\delta,1)$ up to $\min(2\sqrt\delta,1)$ and zero afterwards. The slope is at most $1/2$ and $c\lesssim\delta$ on the increasing part (use boundedness if $\delta\ge1/16$). Since the average of $D$ on any initial interval is bounded, the cost is $O(r^2\delta^{3/2})$. Finally for $\sqrt\delta<r<1/4$ use slope $1-\delta/(4r^2)$ until reaching $r$. Here $x\lesssim r$, $xz\lesssim\delta$, hence $c\lesssim\delta$, and the cost is $O(\delta r^3)$.\fin
\section{Comparing the information models}\label{sec:comparison}

We finish Theorem~\ref{th:four}. The pooled entries of the table
are Theorem~\ref{th:price}. For separate access with shared rows,
at fixed \(0<r<1\) differentiation of~\eqref{eq:common} gives
\[
 (s-r)L'(s)\partial_\rho s=-K(r),\qquad
 \partial_\rho G_\rho(r)=\frac{I(r)}{2\sqrt\rho}-\frac{K(r)}{2D(s)}
                      \qquad(0<\rho<1).
\]
As \(\rho\uparrow1\) the root decreases to \(r\) by strict convexity,
so \(G_\rho(r)\to V\) and the derivative tends to \(2C_s(r)\).
The same equivalent at one follows from the exact value \(\sqrt\rho V\).

For entry noise let \(l=\log(1/(-\log\rho))\sim\log(1/\delta)\)
as \(\rho\uparrow1\). Fix \(0<r<1\) and
\(0<c_-<c(r)<c_+<c(1)\). In Theorem~\ref{th:sharp} take
\(\eps_\pm=c_\pm^2/l^2\) and the corresponding \(c_\pm\).
Both choices give exactly this \(\rho\). The smaller tolerance forces
the best overlap strictly below \(r\) for all sufficiently small
\(\delta\), while the larger permits strictly more. Equivalently the
optimal loss is between \(\eps_-\) and \(\eps_+\), by the closed
region of Theorem~\ref{th:pair}. Send \(c_\pm\) to \(c(r)\).
At one use the perfect agreement argument following
Theorem~\ref{th:sharp}. This completes the comparison.\fin

\subsection{What the earlier coupled bound gives for shared rows}\label{sec:precursor}

We record an alternative lower bound on the pooled shared-row loss
in Theorem~\ref{th:four}. This comparison is independent of the optimal
curve and its small-noise analysis. Fix \(0<r,t<1\), where \(t=\rho\).
For the moment replace \(\chi\) in~\eqref{eq:cov} by an even polynomial
\(\xi\) with nonnegative coefficients, \(\xi(0)=0\), and
\(h=\sqrt{\xi''}>0\) strictly increasing with \(1/h\) concave on \([0,1]\).
On the sphere of radius \(\sqrt N\) let \(Y_1,Y_2\) be centered jointly
Gaussian fields with marginal covariance \(N\xi(q)\) and cross covariance
\(Nt\xi(q)\) at normalized inner product \(q\). Put
\begin{gather*}
 J=\int_0^1 h(q)\dd q,\qquad a=\frac{1-t}{1+t},\\
 F_t(s)=\frac{1-t}{4}\int_0^s \xi''(q)
 \left(\frac1{h(q)}-\frac1{a h(q)+(1-a)h(s)}\right)\dd q .
\end{gather*}
We show that the limit superior of the expected maximum of
\((Y_1(\sigma)+Y_2(\tau))/(2N)\) over \(|\sigma^\top\tau|/N\ge r\)
is at most \(J-F_t(r)\).

\lead{The trial bound.}
Use the coupled interpolation of \citet[Proposition 2.1]{chhs}
as stated in \citet[Proposition 4, (53)--(54)]{chensen}, with zero
external field and zero multiplier. We use the normalization in (54),
where the correction uses \(q\xi''(q)\), the derivative of
\(q\xi'(q)-\xi(q)\). At inverse temperature \(\beta\) take \(b=2\beta h(1)\) and
\[
 x(q)=
 \begin{cases}
   h'(q)/(\beta h(q)^2),&q<1-1/(\beta h(1)),\\
   1,&q\ge1-1/(\beta h(1)),
 \end{cases}
 \qquad
 W(q)=b/\beta-\beta\int_q^1 \xi''(z)x(z)\dd z .
\]
Here \(\xi'(1)=\int_0^1 h^2<h(1)^2\), and the lower endpoint in
\citet[Proposition 2]{chensen} is zero. Thus \(\beta x\) uses their
profile up to the final interval, where we spread the terminal mass
\(1/h(0)-\int_0^1 h'/h^2=1/h(1)\). For large \(\beta\), \(x\) is a
distribution function by concavity of \(1/h\). Below the terminal
interval, \(\beta\xi''x=h'\), while the integral of
\(\beta\xi''x\) over that interval tends to \(h(1)\). Thus
\(W(q)\to h(q)\) for \(q<1\), and \(W(q)\ge W(0)>h(0)/2\)
eventually, as required for the trial bound.

Write \(P_\beta(s)\) for the right side of (54) divided by \(\beta\)
at absolute overlap \(s\). This bounds the limsup of the expected log
partition function of the \emph{sum} divided by \(N\beta\) in a
shrinking window about either signed overlap. With the uniform
probability measure on each sphere, substitution gives
\begin{align*}
 P_\beta(0)&=\int_0^1\frac{\xi''(q)}{W(q)}\dd q
       +\frac{b-1-\log b}{\beta}
       -\beta\int_0^1 q\xi''(q)x(q)\dd q ,\\
 P_\beta(0)-P_\beta(s)&=\frac{1-t}{2}\int_0^s\xi''(q)
 \left(\frac1{W(q)}-\frac1{aW(q)+(1-a)W(s)}\right)\dd q .
\end{align*}
Since \(W\) is nondecreasing, \(P_\beta\) is nonincreasing.
The term subtracted at the end of the first line tends to
\(\int_0^1 qh'(q)\dd q+h(1)=2h(1)-J\).
Dominated convergence now gives \(P_\beta(s)\to2J-2F_t(s)\)
at each \(s<1\), in agreement with the zero-temperature expressions
in \citet[Proposition 5 and Lemma 11]{chensen}.

\lead{Keeping the prescribed overlap.}
In \citet[Theorem 6, (59)]{chensen} the outer supremum at center zero
uses \(r/2\). We adapt their covering argument before sending
\(\beta\) to infinity. For \(0<\zeta<r\), cover the compact set of
signed overlaps of magnitude at least \(r-\zeta\) by finitely many
open windows centered there. By Proposition 4 each can be chosen so
its limiting upper bound on the normalized expected log partition
function is at most \(P_\beta(r-\zeta)\) plus any prescribed error.
The same holds for their union. Indeed the log of a sum costs at
most the log of the number of windows above the largest log, and
each normalized log concentrates with Gaussian Lipschitz constant
at most \(2\sqrt{\xi(1)/N}\). The cover is fixed as \(N\to\infty\).

Around a maximizing pair for the threshold \(r\), take two spherical
caps of Euclidean radius \(u\sqrt N\), \(0<2u<\zeta\). The overlap
changes by at most \(2u\), and the product measure of the caps is
at least \((c u)^{2N}\) for an absolute \(c>0\), by polar integration.
The expected oscillation of the sum divided by \(N\) on these caps
is \(O_\xi(u\sqrt{\log(C/u)})\) by the net estimate of
Section~\ref{sec:upper}, since \(\xi'\) is bounded. Hence the bound
for the maximum of the normalized sum costs at most this oscillation
and \(2\log(1/(cu))/\beta\) beyond the free energy bound.
Take \(N\to\infty\), then \(\beta\to\infty\), then \(u,\zeta\downarrow0\).
Dividing by two proves the claimed bound. Monotonicity at finite
temperature avoided any need to pass uniformly to the endpoint \(s=1\).

\lead{The covariance of absolute projections.}
To reach \(\chi\), truncate the series of
\((2/\pi)(1-\gamma^2q^2)^{-1/2}\) at a sufficiently large even
degree for fixed \(0<\gamma<1\), and integrate twice with zero initial
data to obtain \(\xi\). The inverse square root of the untruncated
function has strictly negative second derivative throughout \([0,1]\).
Convergence in \(C^2\) therefore preserves the required concavity.
The residual \(T=\chi-\xi\) has nonnegative coefficients and
\(T'(1)\to0\) as the degree tends to infinity and then
\(\gamma\uparrow1\), by monotone convergence. Add an independent
pair of residual fields with the same correlation parameter \(t\).
The variance of a marginal increment is
\[
 2N(T(1)-T(q))\le 2NT'(1)(1-q).
\]
Sudakov--Fernique comparison with a linear Gaussian field of coordinate
variance \(T'(1)\) bounds the increase in the expected maximum of the
normalized average by \(\sqrt{T'(1)}\), by bounding each marginal
supremum separately. Thus at fixed \(t\) the bound passes to
\(\xi=\chi\), with \(h=D\) and \(J=V\), by monotone convergence for
\(J\) and uniform convergence of the curvatures on \([0,r]\).

Finally take \(N=d\) and rescale the unit directions by \(\sqrt d\).
The limiting row frequencies in Section~\ref{sec:upper} give the cross
covariance \(dt\chi(q)\), since \(\chi(0)=0\). The replacement proof applies on the
whole closed overlap constraint by taking the internal net there.
Concentration and Section~\ref{sec:sites} transfer the bound to
arbitrary competitive sites, first with a slightly reduced threshold
and then by continuity. As the smaller gain is at most the average,
the pooled shared-row loss is at least \(F_t(r)\) for this covariance.
Only now send \(t\uparrow1\). Since \(\chi'=K\),
\[
 \lim_{t\uparrow1}\frac{F_t(r)}{1-t}
 =\frac14\left(I(r)-\frac{K(r)}{D(r)}\right)=C_s(r).
\]
This argument supplies the converse coefficient without a rule for
achieving it or a way to enforce separate access.

\section{Verification and provenance}

The Lean companion checks parts of the common-rate, shared-row,
profile and small-noise arguments. Its proof map specifies the
assumptions of these reductions. All eight theorems rely on written
arguments, including the Gaussian comparisons, probabilistic limits
and differential equations. Section~\ref{sec:precursor} is entirely
written.

Table~\ref{tab:cost} uses two implementations of~\eqref{eq:shot} with
\(x=1-(1-t)^4\) and \(x=\sin t\), and the endpoint formulas at overlap one.
The displayed digits agree. These illustrations carry no certified
error bounds and no proof depends on them.

\lead{AI assistance.}
The text was generated primarily with AI assistance. AI systems also
contributed to the research, mathematical arguments, numerical
illustration, literature checks, formalization and review. The author
personally checked and understood parts of the work.

\clearpage
\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{20}
\bibitem[Chen(2026)]{chen}
H.-B. Chen. Free energy of spherical vector spin glasses.
\href{https://arxiv.org/abs/2611.00710}{arXiv:2611.00710}.
\bibitem[Chen et~al.(2015)Chen, Hsieh, Hwang, and Sheu]{chhs}
W.-K. Chen, H.-W. Hsieh, C.-R. Hwang, and Y.-C. Sheu.
Disorder chaos in the spherical mean-field model.
\href{https://arxiv.org/abs/1501.02291v1}{arXiv:1501.02291v1}.
\bibitem[Chen and Sen(2016)]{chensen}
W.-K. Chen and A. Sen. Parisi formula, disorder chaos and fluctuation for
the ground state energy in the spherical mixed \(p\)-spin models.
\href{https://arxiv.org/abs/1512.08492v2}{arXiv:1512.08492v2}.
\bibitem[Huang and Sellke(2023)]{hsalgorithm}
B. Huang and M. Sellke. Optimization algorithms for multi-species
spherical spin glasses.
\href{https://arxiv.org/abs/2308.09672}{arXiv:2308.09672}.
\bibitem[Huang et~al.(2026)Huang, Sellke, and Sun]{hss}
B. Huang, M. Sellke, and N. Sun. Algorithmic threshold for high-dimensional
projection pursuit I. General theory.
\href{https://arxiv.org/abs/2608.29416}{arXiv:2608.29416}.
\bibitem[Ko(2018)]{ko}
J. Ko. Free energy of multiple systems of spherical spin glasses with
constrained overlaps. \href{https://arxiv.org/abs/1806.09772}{arXiv:1806.09772}.
\bibitem[Ko(2019)]{kocs}
J. Ko. The Crisanti--Sommers formula for spherical spin glasses with
vector spins. \href{https://arxiv.org/abs/1911.04355}{arXiv:1911.04355}.
\bibitem[Nunley(2026)]{rigidity}
J. Nunley. Pairwise local optimality and rigidity in Gaussian \(k\)-means.
\href{https://hexagonmath.org/2612.04928v2}{Hexagon 2612.04928v2}.
\bibitem[Panchenko and Talagrand(2006)]{pantala}
D. Panchenko and M. Talagrand. On the overlap in the multiple spherical
SK models. \href{https://arxiv.org/abs/math/0604082}{arXiv:math/0604082}.
\bibitem[Shamir and Tishby(2007)]{shamir}
O. Shamir and N. Tishby.
\href{https://proceedings.neurips.cc/paper/2007/hash/812b4ba287f5ee0bc9d43bbf5bbe87fb-Abstract.html}{Cluster stability for finite samples}.
Advances in Neural Information Processing Systems 20, 2007.
\bibitem[von Luxburg(2010)]{luxburg}
U. von Luxburg. Clustering stability. An overview.
\href{https://arxiv.org/abs/1007.1075}{arXiv:1007.1075}.
\bibitem[Assaad(2026)]{assaad}
O.~J. Assaad. Weak limits of multiple Wiener integrals. Representation,
extraction, and realization.
\href{https://arxiv.org/abs/2608.12492}{arXiv:2608.12492}.
\bibitem[De et~al.(2017)De, Mossel, and Neeman]{sim}
A. De, E. Mossel, and J. Neeman. Non interactive simulation of correlated
distributions is decidable.
\href{https://arxiv.org/abs/1701.01485}{arXiv:1701.01485}.
\bibitem[Gamarnik et~al.(2020)Gamarnik, Jagannath, and Wein]{gjw}
D. Gamarnik, A. Jagannath, and A.~S. Wein. Hardness of random optimization
problems for Boolean circuits, low-degree polynomials, and Langevin dynamics.
\href{https://arxiv.org/abs/2004.12063}{arXiv:2004.12063}.
\bibitem[Huang and Sellke(2021)]{hs}
B. Huang and M. Sellke. Tight Lipschitz hardness for optimizing mean field
spin glasses. \href{https://arxiv.org/abs/2110.07847}{arXiv:2110.07847}.
\bibitem[Huang and Sellke(2025)]{hsstable}
B. Huang and M. Sellke. Strong low degree hardness for stable local optima
in spin glasses. \href{https://arxiv.org/abs/2501.06427}{arXiv:2501.06427}.
\bibitem[Jones(2026)]{jones}
C. Jones. Regularity lemma for Gaussian polynomials.
\href{https://arxiv.org/abs/2610.16180}{arXiv:2610.16180}.
\bibitem[Mossel et~al.(2004)Mossel, O'Donnell, Regev, Steif, and Sudakov]{nicd}
E. Mossel, R. O'Donnell, O. Regev, J. Steif, and B. Sudakov.
Non-interactive correlation distillation, inhomogeneous Markov chains,
and the reverse Bonami--Beckner inequality.
\href{https://arxiv.org/abs/math/0410560}{arXiv:math/0410560}.
\bibitem[Sellke(2025)]{sellke}
M. Sellke. Tight low degree hardness for optimizing pure spherical spin
glasses. \href{https://arxiv.org/abs/2504.04632}{arXiv:2504.04632}.
\bibitem[Zhang and Sun(2026)]{zhangsun}
D. Zhang and H. Sun. Query complexity and noise sensitivity share a
threshold in the binary perceptron.
\href{https://arxiv.org/abs/2612.24697}{arXiv:2612.24697}.
\end{thebibliography}
\end{document}